\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem*{restated}{Restatement}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\DeclareMathOperator{\sign}{sign}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}

\title[Training two-layer networks near an exact fit]{Training two-layer networks near an exact fit: gradient lower bound with exponent $3/4$ and the optimal rate $1/t^2$}
\author{Sebastian Senge}
\address{Independent Researcher}
\date{}

\begin{document}

\begin{abstract}
A two-layer student network with absolute-value units is trained on a teacher network with $k$ units of the same kind, with Gaussian inputs and the population squared loss. Once the loss is below a threshold, the gradient is at least a constant times the loss to the power $3/4$, and gradient flow brings the loss to zero at rate $1/t^2$. Gradient descent with a fixed small step size reaches loss $\varepsilon$ after a number of steps of order $1/\sqrt\varepsilon$. These statements hold for every student width and every input dimension. They cannot be improved as guarantees over all starts near an exact fit as soon as the student has one additional neuron and the input dimension is at least two: the exponent $3/4$ and the rate $1/t^2$ are optimal. For a student of exactly the teacher width the exponent is $1/2$ and the loss decays exponentially. The same results hold for ReLU networks with a learned linear term. For orthonormal teacher units the loss threshold is an absolute constant that does not depend on $k$, on the input dimension or on the student width, and for teacher weights in $[1/\kappa,\kappa]$ it depends only on $\kappa$. A condition on the mass of the student units near each teacher line, together with a small gradient, also implies convergence to an exact fit. All results are local.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Background}
In the student-teacher setting a student network is trained to reproduce the function computed by a teacher network. Both are two-layer networks. The student is over-parameterized when it has more hidden units than the teacher. A line of work asks what can be proved about gradient training in this regime. A local convergence theory describes what happens once the loss of the student is already below a threshold: the parameters then converge to an exact fit, and the speed depends on a lower bound for the gradient norm in terms of the loss. Such a theory for mildly over-parameterized two-layer networks with Gaussian inputs is given in \cite{zgj}; it rests on a lower bound for the gradient norm that is linear in the loss.

We study the same model, in the same trainable variables, and ask for the best lower bound on the gradient norm that holds for all student widths. The student is $f(x)=\sum_{i\le m}\|z_i\|\,|z_i\cdot x|$ and the teacher is $\sum_{a\le k}|v_a\cdot x|$, with $m\ge k$. For gradient flow, a gradient lower bound of the form $\|\nabla L\|\ge c\,L^{q}$ gives through $\dot L=-\|\nabla L\|^2\le-c^2L^{2q}$ an exponential decay for $q=1/2$, a decay of order $t^{-2}$ for $q=3/4$ and a decay of order $t^{-1}$ for $q=1$ (Section~\ref{sec:overview}). A smaller exponent is a stronger statement for small loss. The exponent $q=3/4$ is the one that we prove, and we show that no smaller exponent holds at every width $m\ge k+1$.

\subsection{Previous best bound}
Table~\ref{tab:compare} compares the statements that we prove with the local convergence theory of \cite{zgj}. Here $\kappa_1>0$ denotes the constant of the gradient bound $\|\nabla L\|\ge\kappa_1 L$ in \cite{zgj}.

\begin{table}[h]
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{p{0.27\textwidth}|p{0.20\textwidth}|p{0.42\textwidth}}
Near an exact fit & Previous best bound \cite{zgj} & This paper\\\hline
Gradient norm is at least & $\kappa_1\cdot\text{loss}$ & $c\cdot\text{loss}^{3/4}$\\
Gradient descent steps to loss $\varepsilon$, fixed step size & $O(1/\varepsilon)$ & $O(1/\sqrt\varepsilon)$\\
Optimal? & & yes, for every width $m\ge k+1$ and $d\ge2$\\
Loss threshold & polynomial in the teacher data & polynomial in the teacher data, with explicit constants\\
Loss threshold for $k$ orthonormal teacher units & polynomial in $1/k$, degree not stated & an absolute constant, for every $k$, $d$ and $m$; with weights in $[1/\kappa,\kappa]$, a constant depending only on $\kappa$
\end{tabular}
\caption{Comparison with the local convergence theory of \cite{zgj} for the same model and the same trainable variables.}\label{tab:compare}
\end{table}

\subsection{Results}
Here and below $L=\tfrac12\E(f-f_*)^2$ is the population loss, $\nabla L$ is its gradient in the trainable rows $z_i$, and an exact fit is a parameter with $L=0$. The precise setting is in Section~\ref{sec:setting}. The constants $\varepsilon_0,c,\eta_0,a$ are defined by the explicit formulas of Proposition~\ref{prop:const} below. Theorems~\ref{thm:grad} to~\ref{thm:mass} are proved in Appendices~\ref{app:A} to~\ref{app:I}.

\begin{theorem}[Gradient]\label{thm:grad}
For $L\le\varepsilon_0$ the gradient satisfies $\|\nabla L\|\ge c\,L^{3/4}$.
\end{theorem}

\begin{theorem}[Training]\label{thm:train}
From every start with $L\le\varepsilon_0$, gradient flow and gradient descent with any fixed step $\eta\le\eta_0$ satisfy
\[
 L(t)\le\big(L(0)^{-1/2}+a\,t\big)^{-2},
\]
if $L(0)>0$, where $t=n\eta$ after $n$ steps; if $L(0)=0$ the loss stays zero. The path has finite length and converges to an exact fit.
\end{theorem}

\begin{proposition}[Explicit constants]\label{prop:const}
Let $0<A_-\le\|v_a\|\le A_+$ and let $\sigma$ be a lower bound for the sine of the angle between two teacher lines ($\sigma=1$ for $k=1$). Theorems~\ref{thm:grad} and~\ref{thm:train}, and their versions with a learned linear term, hold with
\[
 \varepsilon_0=2^{-584}\min(1,A_-)^2(\sigma/k)^{110},\qquad
 c=2^{-152}(\sigma/k)^{28}(1+kA_+)^{-1/2},\qquad
 \eta_0=2^{-10}(1+kA_+)^{-2},
\]
and $a=c^2/2$ for gradient flow and $a=c^2/4$ for gradient descent. The reciprocals of $\varepsilon_0$, $c$ and $\eta_0$ are bounded by polynomials in $k$, $1/A_-$, $A_+$ and $1/\sigma$. For a target $\varepsilon>0$ and positive initial loss, gradient descent with step $\eta\le\eta_0$ reaches loss $\varepsilon$ after
\[
 n=\left\lceil\frac{(\varepsilon^{-1/2}-L(0)^{-1/2})_+}{a\eta}\right\rceil
\]
steps.
\end{proposition}

\begin{theorem}[Optimality]\label{thm:opt}
Let $d\ge2$ and $m\ge k+1$. For every such teacher no exponent below $3/4$ is possible, and for each method there are starts arbitrarily close to an exact fit from which the loss stays between two positive multiples of $1/(1+t)^2$ for all times. In these starts $k$ student rows fit the teacher exactly and one additional row is small.
\end{theorem}

\begin{theorem}[ReLU with a learned linear term]\label{thm:relu}
For the student $b\cdot x+\sum_i\|z_i\|(z_i\cdot x)_+$ and the teacher $b_*\cdot x+\sum_a(v_a\cdot x)_+$, with $(s)_+=\max(s,0)$ and $b$ trained together with the rows, the conclusions of Theorems~\ref{thm:grad} to~\ref{thm:opt} hold for the joint gradient.
\end{theorem}
In Theorems~\ref{thm:relu} to~\ref{thm:mass}, for ReLU students the loss $L$ is the half mean square $\tfrac12\E(f-f_*)^2$ of the ReLU model including the linear term, and the gradient is the joint gradient in the rows and $b$. This loss is called $\mathcal E$ in Appendices~\ref{app:A}, \ref{app:C} and~\ref{app:D}, $\ell$ in Appendix~\ref{app:E} and $\mathcal L$ in Appendices~\ref{app:H} and~\ref{app:I}.

\begin{theorem}[Absolute threshold]\label{thm:thr}
Let the teacher rows $v_a$ be orthonormal, $1\le k\le d$. There are absolute constants $c_*,c'>0$ such that at every parameter with $L\le c_*$ the gradient satisfies $\|\nabla L\|\ge c'k^{-1/4}L^{3/4}$ for absolute values, and $\|\nabla L\|\ge c'k^{-3/4}L^{3/4}$ for ReLU students with a learned linear term. From every start with $L\le c_*$, gradient flow converges to an exact fit, and the loss at time $t$ is at most $Ck/t^2$ for absolute values and at most $Ck^3/t^2$ for ReLU students, with an absolute constant $C$. The constants $c_*$, $c'$ and $C$ do not depend on $k$, $d$ or $m$, and nothing else is assumed about the start. For the teacher $\sum_a\omega_a|v_a\cdot x|$, or $b_*\cdot x+\sum_a\omega_a(v_a\cdot x)_+$, with $1/\kappa\le\omega_a\le\kappa$, the same statements hold with constants $c_*$, $c'$, $C$ that depend only on $\kappa$.
\end{theorem}

\begin{theorem}[Mass near every teacher line]\label{thm:mass}
Take the ReLU model with a learned linear term and orthonormal teacher rows $v_a$, $1\le k\le d$. There are absolute constants $\vartheta,c_1>0$ such that the following holds for every student width. Suppose that for every $a$ the rows $z_i$ with $|\cos(z_i,v_a)|\ge(1+\vartheta^2)^{-1/2}$ have total squared length $\sum\|z_i\|^2$ at least $1-\vartheta$, and that $\|\nabla L\|\le c_1/k$. Then $L$ is below the threshold of Theorem~\ref{thm:thr}, and gradient flow converges to an exact fit. In particular, every critical point with this much mass near each teacher line is an exact fit. No upper bound on the mass is assumed, and the mass near a line can be divided between its two directions in any way.
\end{theorem}

\begin{proposition}[Exact width]\label{prop:width}
For $m=k$ the optimal exponent is $1/2$ and the loss decays exponentially. For $d\ge2$ one additional neuron therefore changes the guaranteed local rate from exponential to $1/t^2$.
\end{proposition}

The precise form of Theorem~\ref{thm:opt} (including the dependence of the constants on the start), of the optimality part of Theorem~\ref{thm:relu} and of Proposition~\ref{prop:width} is stated in Appendices~\ref{app:E} and~\ref{app:G}. The dependence of the constants on $k$ in Theorem~\ref{thm:thr} is $c'k^{-\alpha}$ with $\alpha=1/4$ (absolute values) and $\alpha=3/4$ (ReLU), and $L(t)\le 4(c')^{-4}k^{4\alpha}/t^2$, which gives the powers $k$ and $k^3$ above. The threshold $c_*$ is called $c$ in Appendices~\ref{app:H} and~\ref{app:I}.

\begin{remark}[The linear term matters for Theorem~\ref{thm:thr}]
For ReLU students and teachers without a linear term, with orthonormal teacher units and $k=m=d$, there are local minima whose loss is $(1/2-2/\pi^2)/k+O(k^{-3/2})$ \cite{af}. In that model no absolute threshold is possible. In these minima one student row points to the opposite side of its teacher unit. Absolute values do not distinguish the two sides, and in the ReLU model of Theorem~\ref{thm:relu} the linear term absorbs the difference.
\end{remark}

\subsection{Relation to earlier work}
In \cite{zgj} a local gradient bound $\|\nabla_Z L\|\ge\kappa_1L$ and an iteration bound of order $1/\varepsilon$ for a fixed step size and fixed teacher data are proved (Theorems 3 and 4 of its arXiv version) for the absolute-value model in the same trainable variables and the same loss normalization. For fixed data the ratio of the gradient lower bound of Theorem~\ref{thm:grad} to that bound is $(c/\kappa_1)L^{-1/4}$, which exceeds one for $0<L<(c/\kappa_1)^4$, where both bounds apply. The iteration dependence in Theorem~\ref{thm:train} is of order $1/\sqrt\varepsilon$ for a fixed step size. Both loss thresholds are polynomial in the teacher data, in the sense that their reciprocals are bounded by polynomials in $k$, $1/A_-$, $A_+$ and $1/\sigma$; the line angle used in \cite{zgj} is at least its sine. We make no claim about which of the two thresholds is larger.

For a single ReLU neuron without a linear term, with the rows themselves as trainable variables, randomly initialized training has rate $t^{-3}$ \cite{xd}. The parametrization there differs from the one used here and in \cite{zgj}. The statement of \cite{xd} concerns a different model, a different parametrization and a random start; the statements proved here are local, concern the parametrization $z\mapsto\|z\|z$ of the rows, and require a learned linear term in the ReLU case. The two statements concern different models and starts.

\section{Setting and notation}\label{sec:setting}

\subsection{The model}
The student is
\[
 f(x)=\sum_{i\le m}\|z_i\|\,|z_i\cdot x|,
\]
with rows $z_i\in\R^d$, and the teacher is $f_*(x)=\sum_{a\le k}|v_a\cdot x|$, with $m\ge k$ and nonzero $v_a\in\R^d$ on pairwise different lines. The input $x$ is a standard Gaussian vector in $\R^d$ and $L=\tfrac12\E(f-f_*)^2$. The teacher rows may be linearly dependent. Write $v_a=A_ae_a$ with $A_a>0$ and $\|e_a\|=1$. Training is by gradient flow $\dot Z=-\nabla L(Z)$ or gradient descent $Z^+=Z-\eta\nabla L(Z)$ in the rows $Z=(z_i)_i$.

For a learned linear term the student is $b\cdot x+f(x)$ and the teacher $b_*\cdot x+f_*(x)$. In the ReLU model the absolute values are replaced by $(\cdot)_+$, so the student is $b\cdot x+\sum_i\|z_i\|(z_i\cdot x)_+$ and the teacher $b_*\cdot x+\sum_a(v_a\cdot x)_+$, and $b$ is trained together with the rows in Euclidean coordinates.

\subsection{Constants}
Fix $k$, bounds $0<A_-\le A_+$ and a separation $0<\sigma\le1$, and assume
\[
 A_-\le A_a\le A_+,\qquad \sqrt{1-(e_a^Te_j)^2}\ge\sigma\quad(a\ne j).
\]
Use $\sigma=1$ for one line. All constants of Theorems~\ref{thm:grad}, \ref{thm:train}, \ref{thm:opt} and~\ref{thm:relu} are uniform in the data $k,A_-,A_+,\sigma$ and independent of $m$, $d$ and $b_*$. Put
\[
 H=k/\sigma,\qquad l=\min(1,A_-),\qquad W=1+kA_+ .
\]
With these symbols $\varepsilon_0=2^{-584}l^2H^{-110}$, $c=2^{-152}H^{-28}/\sqrt W$ and $\eta_0=2^{-10}W^{-2}$. The letter $C$ denotes a constant that may change from line to line, and a subscript indicates an additional fixed choice.

\subsection{Notation used in the appendices}
Put $\mu=\E|X_1|=\sqrt{2/\pi}$, $w_i=\|z_i\|z_i$, $r_i=\|z_i\|^2$, $u_i=z_i/\|z_i\|$ for $r_i>0$, $S=\sum_ir_i$, $\phi_w(x)=|w^Tx|$, $g=\sum_i\phi_{w_i}-\sum_a\phi_{v_a}$, $L=\frac12\|g\|_2^2$ and $\delta=\sqrt{2L}$. The function norm $\|\cdot\|_2$ is taken under the Gaussian law. The symbols $\mathcal E$, $\beta$, $\tau$, $\rho$ for the losses with a linear term are defined in Appendix~\ref{app:A}.

Some letters have different meanings in different parts of the paper. We use the following conventions. In Appendices~\ref{app:A} to~\ref{app:G}, $\varpi=q_0^{N-3}$ (a small number defined in Appendix~\ref{app:B}), $\Delta_0$ is the threshold on $\delta$ in Appendix~\ref{app:C}, and $\eta$ is the step size of gradient descent. In Appendix~\ref{app:H} the weights of the teacher are $\omega_a$, the standard normal density is $\varphi$, $\varsigma$ denotes a fixed direction in a plane, $\upsilon=5h^2/2$ and $\psi$ is an angle between unit vectors, $\Xi_i$ is a row direction, $\mathfrak E_j$ are tensors, $\mathcal A_a$ is the quantity $\sum_{i\in N_a}p_is_i^2$, $\varepsilon$ is a small parameter and $\mathcal L$ is the total loss. In Appendix~\ref{app:I} the mass parameter is $\vartheta$ (the letter $\eta$ is reserved for the step size), $\mathsf D=\|g\|_{L^2}$ with the normalized function $\tilde\phi=\phi/\mu$, and $\varsigma=\|\nabla_Z(\mathsf D^2/2)\|$. In this appendix $\beta$, $\varrho_a$, $\delta_a$, $K_1$ and $C_0,C_1,C_2$ are local. The constant of the gradient bound of \cite{zgj} is called $\kappa_1$ and the weight bound of Theorem~\ref{thm:thr} is $\kappa$. All other letters ($B$, $D$, $E$, $H$, $J$, $K$, $M$, $P$, $Q$, $R$, $T$, $V$, $W$, $Z$ with subscripts) are local to the appendix and section in which they are defined. In Appendices~\ref{app:H} and~\ref{app:I} the symbol $C$ denotes an absolute constant or a constant depending only on $\kappa$, as stated there.

\section{Overview of the proof}\label{sec:overview}

\subsection{From a gradient bound to rates}
Let $E(t)$ be the loss along the flow, so that $\dot E=-\|\nabla E\|^2$. If $\|\nabla E\|\ge c\,E^{3/4}$ then, while $E>0$, $(E^{-1/2})'=\|\nabla E\|^2/(2E^{3/2})\ge c^2/2$ and hence $E(t)\le(E(0)^{-1/2}+c^2t/2)^{-2}$. Also $-(E^{1/4})'\ge(c/4)\|\nabla E\|$, so the path length after time $t$ is at most $4E(t)^{1/4}/c$ and the parameters converge. For gradient descent the same computation is done with convexity of $x^{-1/2}$ and concavity of $x^{1/4}$, using that the gradient is Lipschitz on a ball of radius $8W$ that contains the sublevel set and every step from it; this needs a step $\eta\le\eta_0$ (Appendix~\ref{app:D}). Thus Theorem~\ref{thm:train} is a consequence of Theorem~\ref{thm:grad} and a Lipschitz bound. For a general exponent $q$ in $\|\nabla E\|\ge c\,E^q$ the same computation gives an exponential decay for $q=1/2$ and a decay of order $t^{-1}$ for $q=1$, which is the order corresponding to a gradient bound linear in the loss. The exponent $3/4$ gives $t^{-2}$, and it cannot be replaced by a smaller exponent when one additional row is present (Theorem~\ref{thm:opt}).

\subsection{Geometry of the student}
Write $w_i=\|z_i\|z_i=r_iu_i$. The output of row $i$ is $r_i\,|u_i\cdot x|$, and the output map $w\mapsto|w\cdot x|$ into $L^2$ has the isometric derivative $h\mapsto\sign(u\cdot X)\,h\cdot X$. The gradient in $z_i$ is $\sqrt{r_i}(I+u_iu_i^T)d_i$ with $d_i$ the gradient in $w_i$, so up to a factor two the gradient norm is $G=(\sum_ir_i\|d_i\|^2)^{1/2}$, with $G\le\sqrt S\,\delta$ and $\|\nabla_ZL\|\le2\sqrt S\,\delta$. The mean of $g$ gives $|S-\sum_aA_a|\le\delta/\mu$. The proof of Theorem~\ref{thm:grad} is a proof that $G\ge c\,\delta^{3/2}$, which is done by exhibiting a direction in parameter space along which the derivative of $L$ is at most $-\delta^2/2$ and whose squared length, weighted by $1/r_i$ on the raw rows $w_i$, is at most $C\delta$.

\subsection{Step 1: the student rows lie near the teacher lines}
Assign each active row to a closest teacher line. Let $s_i$ be the sine of the angle between $u_i$ and its line and $M_2=\sum_ir_is_i^2$. Appendix~\ref{app:B} constructs a polynomial $P$ on the sphere, of an even degree $N$, with $P(u)\ge\frac12\min_as(u,e_a)^2$ and with $P$ and its spherical gradient vanishing at all teacher lines. The construction uses an interpolation at the teacher lines, which is possible because the lines are separated by $\sigma$ and the degree is large. A Hermite polynomial test function $T$ has $\E[T\phi_u]=P(u)$. Since the teacher terms pair to zero, $\frac12M_2\le\E[Tg]\le8kN^2\delta$. Thus $M_2\le C_M\delta$: only a mass of order $\delta$ sits at positive angle.

\subsection{Step 2: small angles and a cell inequality}
The bound $M_2\le C_M\delta$ is not enough near the lines, because rows of very small angle do not contribute much to $M_2$. Near the hyperplane $e_a^TX=0$ the teacher is affine in $e_a^TX$ on the interval $[t,2t]$ once the other coordinates $e_j^TX$ are not small, and a bump test function in this coordinate pairs to zero with the teacher and positively with each student row of tilt in the shell $t/2<s_i\le t$. This gives $\sum_{t/2<s_i\le t}r_i\le C_s\delta t^{-3/2}$ and hence $\sum_{s_i\le b_0}r_is_i^2\le C_t\sqrt{b_0}\,\delta$.

To recover the teacher from the student we use a cell inequality: for any matrix $B$ with $k$ rows, the function $\sum_j\sign(e_j^TX)B_j^TX$ has $L^1$ norm at least $\nu\|B\|$. It is proved by testing, for each $a$, against two functions in the coordinate $e_a^TX$ near zero, on the event that all other signs are fixed. Applied to $B_a=\sum_{a(i)=a}r_iu_i-A_ae_a$ it gives $\|B\|\le C_B\delta$, so the mass of each group is $A_a$ up to $O(\delta)$.

\subsection{Step 3: a descent direction}
Keep the rows with $s_i\le b_0$ and define new rows $w_i'$ on the teacher lines with the correct total masses. The derivative of the student output along $\mathbf W-\mathbf W'$ is $g+Q$ with $Q\ge0$, and the squared length of the direction, weighted by $1/r_i$, is at most $C_D\delta$. The inequality $\E[gQ]\ge-\delta^2/2$ follows from $g\ge-\sum_a|B_a^TX|$ and the estimates of Step 2, by the choice of $b_0$. Weighted Cauchy-Schwarz gives $G\sqrt{C_D\delta}\ge\delta^2/2$, so the direction towards the fit has negative derivative at positive loss, and dividing with $\delta=\sqrt{2L}$ gives $G\ge c_LL^{3/4}$.

\begin{figure}[h]
\centering
\begin{tikzpicture}[scale=1.0,>=stealth]
 \draw[gray,dashed] (-0.5,0) -- (6.4,0);
 \draw[->,thick] (0,0) -- (5.0,0) node[below right] {$\sqrt{A_a}\,e_a$};
 \draw[->,thick,blue!60!black] (0,0) -- (3.0,0.9) node[above right] {student row $z_1$};
 \draw[->,thick,red!60!black] (0,0) -- (2.4,-0.6) node[below right] {student row $z_2$};
 \node at (-0.3,-0.3) {$0$};
\end{tikzpicture}
\caption{Two student rows sharing the work of one teacher row $v_a=A_ae_a$. Their squared lengths add up to $A_a$ up to $O(\delta)$, and their angles to the line $\R e_a$ are small. The descent direction of Step 3 moves both rows onto the line, with the total mass kept fixed.}
\end{figure}

\subsection{Step 4: smoothness, linear terms, training}
The gradient is locally Lipschitz, also across zero rows, on the set $L\le\varepsilon_0$, with a constant of order $W^2$ (Appendix~\ref{app:D}). This gives global existence of the flow, a descent inequality for gradient descent for $\eta\le\eta_0$, and with Step 3 the rates of Theorem~\ref{thm:train}. For a learned linear term we use the residual $(\tau g,\beta)$ with $\beta=y+\rho(\sum_iw_i-V)$, $y=b-b_*$, $V=\sum_av_a$, and $(\tau,\rho)=(1,0)$ for absolute values and $(\tau,\rho)=(1/2,1/2)$ for ReLU. The gradient of the extra term is controlled by $\|\beta\|$, so the inequality of Step 3 transfers to the full gradient (Appendix~\ref{app:C}).

\subsection{Step 5: optimality}
Take the padded fit $Z_*=(\sqrt{A_a}e_a)_a$ and add one row $\sqrt r\,u$ with $r$ small. The extra row contributes $r\,\Phi(u)$ to the residual, where $\Phi(u)$ is built from $\phi_u$. Displacing the main rows by $h=-r\,a(u)$ cancels the part of $\Phi(u)$ in the range of the tangent map $J$ of the $k$ main rows, and the residual is $r\,\xi(u)+O(r^{3/2})$, where $\xi(u)=(I-P_J)\Phi(u)$ is the component orthogonal to that range and $P_J$ the orthogonal projection onto it. Hence the loss is of order $r^2$ and the gradient of order $r^{3/2}$ when $\|\xi(u)\|^2=\mathcal H(u)$ is bounded below. Such a direction $u$ exists because $\mathcal H$ vanishes only on the teacher lines, which follows from the polynomial of Step 1. Hence the ratio $\|\nabla L\|/L^{\alpha}$ tends to zero for every $\alpha<3/4$ (Appendix~\ref{app:E}).

For the rate, the extra row moves slowly: $\dot r=-4r\langle\mathcal R,\Phi(u)\rangle$, with a bounded right side of order $r^2$, so $r(t)\ge(r_0^{-1}+C_2t)^{-1}$, while the main rows follow the tangent solution up to an error of order $r^{3/2}$. The direction of the extra row changes slowly too. A topological argument (a continuous self-map of a sphere homotopic to the identity is onto) picks, for each time horizon, an initial direction for which $\mathcal H(u)\ge\mathcal H_*/2$ holds up to that horizon, where $\mathcal H_*$ is the maximum of $\mathcal H$ on the unit sphere of a subspace $E$ containing the teacher lines (Appendix~\ref{app:E}), and compactness gives one direction valid for all horizons. Then $L\ge h_*r^2/16$ at all times, which together with Theorem~\ref{thm:train} gives two-sided $t^{-2}$ bounds (Appendix~\ref{app:F}). For exactly $m=k$ the tangent map is injective on the whole parameter space and the gradient is at least $c\sqrt L$, which gives exponential decay (Appendix~\ref{app:G}).

\subsection{Step 6: thresholds independent of \texorpdfstring{$k$}{k}}
For orthonormal teachers (Theorem~\ref{thm:thr}) the polynomial test of Step 1 is not usable, since its constants grow with $k$. Instead the proof expands the squared loss through the kernel $K(x,y)=\langle\bar\phi(x),\bar\phi(y)\rangle=\mu^2\|x\|\|y\|J(\hat x\cdot\hat y)$ with $J(q)=\sqrt{1-q^2}+q\arcsin q-1$, a power series with positive coefficients. Low moments of the rows control the masses and directions in caps about the lines, a bump test at a common dyadic scale controls the mass at small tilt, and two test functions on each cap (the second-order remainder of $\phi$ and a trapezoidal-rule remainder) are compared through the constant $0.51^2=0.2601$, which exceeds the bound $517/2043<0.253060$ that is proved. The approximant $H$ of the teacher then has $\|H-G_*\|_2\le0.8\,\delta$, and the direction $\Delta_i=J_i^{-1}(w_i-d_i)$ gives the gradient bound. All constants are independent of $k$ except through the length of the direction, which costs $k^{1/4}$. The ReLU case adds the linear term through $\zeta=b-b_*+\frac12(\sum_iw_i-\sum_a\omega_ae_a)$ and costs a further $k^{1/2}$. Theorem~\ref{thm:mass} uses the same approximation with a normalization $\tilde\phi=\phi/\mu$ and replaces the smallness of the loss by mass near each line and a small gradient (Appendix~\ref{app:I}).

\subsection{Numerical illustration}
The script \texttt{check\_rate.py} follows gradient flow for $k=1$, $d=2$ and $v_1=e_1$ from the start with rows $(1,0)$ and $(0,\sqrt r)$, $r=0.02$. The product $L(t)(1/r+t)^2$ settles near a positive constant. Reported values are the following.
\begin{center}
\begin{tabular}{c|cccccc}
$t$ & 0 & 10 & 100 & 500 & 2000 & 10000\\\hline
$L(t)(1/r+t)^2$ & 0.500 & 0.195 & 0.081 & 0.059 & 0.054 & 0.053
\end{tabular}
\end{center}
The same script compares the gradient formulas with finite differences and prints $\|\nabla L\|/L^{3/4}$ for several families of perturbed fits. The script \texttt{check\_constants.py} checks the chain of scalar constants of Appendices~\ref{app:B} and~\ref{app:C} in exact arithmetic on a finite grid of values, and the interpolating polynomial for nearly parallel teachers (Section~\ref{sub:scripts}). The program \texttt{check\_threshold.cpp} minimizes $k^{1/4}\|\nabla L\|/L^{3/4}$ over structured families of absolute-value students, with the exact kernel formulas and $k=d$. The smallest values found for losses between $10^{-6}$ and $10^{-4}$ do not fall towards zero as $k$ grows.
\begin{center}
\begin{tabular}{c|ccccc}
$k$ & 1 & 2 & 4 & 8 & 16\\\hline
Smallest ratio found & 28.0 & 4.0 & 3.7 & 4.0 & 4.2
\end{tabular}
\end{center}
The scripts are available in \cite{laif}.

\section{Limits}\label{sec:limits}
\begin{itemize}
\item The results are local. They say nothing about reaching the small-loss region. The explicit constants are far from optimal, and the constants of Theorem~\ref{thm:opt} and of the case $m=k$ are not made explicit. The thresholds of Theorem~\ref{thm:grad} and of \cite{zgj} are polynomial in the teacher data; no claim is made about which of the two is larger.
\item Theorems~\ref{thm:thr} and~\ref{thm:mass} are for orthonormal teacher directions and for gradient flow, and Theorem~\ref{thm:mass} is for equal weights. Their constants are not explicit. Theorem~\ref{thm:mass} does not say when training reaches a state with mass near every teacher line.
\item The slow starts of Theorem~\ref{thm:opt} are shown to exist. Their share among all starts near a fit is not determined.
\item For a single ReLU neuron without a linear term, with the rows themselves as trainable variables, randomly initialized training has rate $t^{-3}$ \cite{xd}. The parametrization there differs from the one used here and in \cite{zgj}.
\item Inputs are Gaussian, the gradient is the population gradient, and output weights are positive.
\item The numerical checks of constants are finite computations (Section~\ref{sub:scripts}) and the numerical illustration is for one start. They do not replace the proofs.
\item The proofs are written out in full and are not formalized in Lean.
\end{itemize}

\section*{Use of AI}
The results, the proofs and the text were developed with the help of Claude (Anthropic). The author chose the problem and is responsible for the content.

\appendix
\typeout{==appA==}\section{Notation and exact gradient relations}\label{app:A}
Appendices~\ref{app:A} to~\ref{app:G} contain the proofs of Theorems~\ref{thm:grad}, \ref{thm:train}, \ref{thm:opt} and~\ref{thm:relu}, of Proposition~\ref{prop:const} and of Proposition~\ref{prop:width}. They use the setting of Section~\ref{sec:setting} and the symbols $H$, $l$, $W$ defined there. Appendices~\ref{app:H} and~\ref{app:I} contain the proofs of Theorems~\ref{thm:thr} and~\ref{thm:mass} and can be read independently of Appendices~\ref{app:A} to~\ref{app:G}. In Appendices~\ref{app:H} and~\ref{app:I} some letters have a local meaning, as listed in Section~\ref{sec:setting}.

\subsection{Notation, parametrization and exact gradient relations}
Let $X$ have law $N(0,I_d)$. Function norms and inner products are taken under this law. We use Euclidean norms on vectors, Frobenius norms on matrices and the sum of squared norms for the squared norm on a product. Write
\begin{equation*}
v_a=A_a e_a,\qquad A_a>0,\qquad \|e_a\|=1
 \quad(1\le a\le k).
\end{equation*}

The $k\ge1$ teacher lines are distinct. The vectors $e_a$ need not be linearly independent. The student has $m\ge k$ rows $z_i\in\mathbb R^d$, with no restriction on their span. We write vectors as columns in formulas and stack their transposes to form matrices. Put
\begin{equation*}
w_i=\|z_i\|z_i,\qquad r_i=\|z_i\|^2,\qquad
 u_i=z_i/\|z_i\|\quad(r_i>0),\qquad
 S=\sum_i r_i,\qquad A=\sum_a A_a .
\end{equation*}

For $\phi_w(x)=|w^Tx|$ define
\begin{equation*}
g=\sum_i\phi_{w_i}-\sum_a\phi_{v_a},\qquad
 L(Z)=F(\mathbf W)=\tfrac12\|g\|_2^2,\qquad \delta=\sqrt{2L}.
\end{equation*}

Thus the trainable rows are $z_i$ and the matrix $\mathbf W$ has raw rows $w_i$. Taking means gives
\begin{equation*}
|S-A|\le\delta/\mu,\qquad \mu=\mathbb E|X_1|=\sqrt{2/\pi}. \tag{P1}\label{P1}
\end{equation*}

At $w\ne0$ the derivative of $w\mapsto\phi_w$ into $L^2$ is the isometry
\begin{equation*}
D_u h=\operatorname{sign}(u^TX)h^TX,\qquad u=w/\|w\|.
\end{equation*}

Indeed, the remainder divided by the increment norm tends to zero off the hyperplane $w^TX=0$ and is bounded by $2\|X\|$. We take $\operatorname{sign}(0)=0$. The derivative of $z\mapsto\|z\|z$ at a nonzero row is $\sqrt r\,U_u$ with $U_u=I+uu^T$. At zero the row output has norm $\|z\|^2$ and derivative zero. Omit zero rows from sums involving directions or raw derivatives. With
\begin{equation*}
d_i=\nabla_{w_i}F=D_{u_i}^*g,\qquad G^2=\sum_i r_i\|d_i\|^2
\end{equation*}
we have, since $U_u^2=I+3uu^T$,
\begin{equation*}
\nabla_{z_i}L=\sqrt{r_i}\,U_{u_i}d_i,\qquad
 \|\nabla_Z L\|^2=G^2+3\sum_i r_i(u_i^Td_i)^2,\qquad
 G\le\|\nabla_Z L\|\le2G\le2\sqrt S\,\delta . \tag{P2}\label{P2}
\end{equation*}

For a learned linear term write $y=b-b_*$ and $V=\sum_a v_a$. We shall also use the residual and loss
\begin{equation*}
\beta=y+\rho\left(\sum_i w_i-V\right),\qquad
 \mathcal R=(\tau g,\beta)\in L^2\oplus\mathbb R^d,\qquad
 \mathcal E=\tfrac12\|\mathcal R\|^2=\tau^2 L+\tfrac12\|\beta\|^2. \tag{P3}\label{P3}
\end{equation*}

We use two choices of $(\tau,\rho)$, namely $(1,0)$ and $(1/2,1/2)$. The first describes absolute values with linear terms $b^Tx,b_*^Tx$ in student and teacher. The second describes ReLU with the same linear terms, since $s_+=(|s|+s)/2$, even and odd functions are orthogonal, and $\|\beta^TX\|_2=\|\beta\|$. The original absolute-value loss is the first case on $y=0$. Direct differentiation gives
\begin{equation*}
\nabla_b\mathcal E=\beta,\qquad
 \nabla_{z_i}\mathcal E=\sqrt{r_i}\,U_{u_i}(\tau^2 d_i+\rho\beta). \tag{P4}\label{P4}
\end{equation*}

Again the gradient at a zero row is zero. We always train in the Euclidean coordinates $(Z,b)$ when $b$ is present.

\typeout{==appB==}\section{Controlling angular deviations}\label{app:B}
This appendix proves two estimates for rows of the student. The first, \eqref{P7}, bounds the weighted squared sine $M_2$ of the angles between rows and their closest teacher lines by a multiple of $\delta$. The second, \eqref{P8}, bounds the mass of rows at small angles near each teacher line. Both use a spherical polynomial and a Gaussian test function. The numerical constants of this appendix that are checked by script are listed in Section~\ref{sub:scripts}.

We first study $L$ alone. Assign each active row to a closest teacher line $a(i)$, breaking ties arbitrarily. For this part of the proof we may reverse row signs, an isometry preserving $L$ and $G$. Choose signs so that
\begin{equation*}
c_i=u_i^Te_{a(i)}\ge0,\qquad s_i=\sqrt{1-c_i^2},\qquad M_2=\sum_i r_i s_i^2.
\end{equation*}

\subsection{Interpolating values and spherical gradients}

We seek one function $T$ of the Gaussian input whose pairing with $\phi_u$ vanishes at the teacher lines and dominates a fixed multiple of the squared distance to the nearest line. For unit $u,v$ use
\begin{equation*}
s(u,v)=\sqrt{1-(u^Tv)^2}=\|uu^T-vv^T\|_{\rm op}.
\end{equation*}

For distinct lines the difference of the projectors on their plane has trace zero and determinant $-s(u,v)^2$. For coincident lines it is zero. This proves the formula and hence the triangle inequality.

Choose the even degree
\begin{equation*}
N=2\lceil256\sigma^{-2}\log(eH)\rceil,\qquad
 q_0=\sqrt{1-\sigma^2/4},\qquad \varpi=q_0^{N-3}.
\end{equation*}

Since $\log(eH)\le H$ and $N\ge512$, we have $N\le514H^3$ and $\log\varpi\le-(N-3)\sigma^2/8\le-N\sigma^2/16\le-32\log(eH)$. Thus
\begin{equation*}
kN^3\varpi\le514^3 H^{10}(eH)^{-32}\le2^{-10},
\end{equation*}
using $H\ge1$ and $(8/3)^{32}>1024\cdot514^3$.

Use coefficient blocks $\zeta_a=(\lambda_a,b_a)$ with $b_a\perp e_a$, and norm $\|\zeta\|_{\max}=\max_a(|\lambda_a|+\|b_a\|)$. Define
\begin{equation*}
F_a(u)=(e_a^Tu)^{N-1}(\lambda_a e_a+b_a)^Tu,\qquad
 P(u)=1-\sum_a F_a(u).
\end{equation*}

Map $\zeta$ to the values and spherical gradients of $\sum_a F_a$ at all $e_j$, with the same norm on the resulting blocks. Writing $x=e_a^Tu$ and $v=\lambda_a e_a+b_a$, the spherical gradient of $F_a$ is
\begin{equation*}
(I-uu^T)\big[(N-1)x^{N-2}(v^Tu)e_a+x^{N-1}v\big].
\end{equation*}

The diagonal block is therefore the identity. For $s(u,e_a)\ge\sigma/2$ we have $|x|\le q_0$, so the absolute value and gradient norm cost at most $\varpi\|v\|$ and $N\varpi\|v\|$, respectively. In particular this holds at every other teacher. Writing $\|K\|_{\max\to\max}$ for the operator norm induced by the block norm, the map is $I+K$ with
\begin{equation*}
\|K\|_{\max\to\max}\le k(1+N)\varpi\le1/(512N^2).
\end{equation*}

For $\zeta^0=((1,0))_a$ take $\zeta=(I+K)^{-1}\zeta^0$. The geometric series and its tail give
\begin{equation*}
\|\zeta\|_{\max}\le2,\qquad
 \|\zeta-\zeta^0\|_{\max}\le2\|K\|_{\max\to\max}\le1/(256N^2).
\end{equation*}

Hence $P$ and its spherical gradient vanish at all teachers. Evenness gives the same conclusion at their antipodes. For one teacher $K=0$ and $P(u)=1-(e_1^Tu)^N$. In dimension one this is identically zero on the sphere and all tangent spaces there are zero.

We claim that on the whole sphere
\begin{equation*}
P(u)\ge\tfrac12\min_a s(u,e_a)^2.
\end{equation*}

Outside the open caps of line radius $\sigma/2$, $P\ge1-2k\varpi\ge1/2$. Inside a cap orient $u$ towards its centre $e_a$. For $\theta=\arcsin s(u,e_a)>0$ take the unit speed great circle arc $u(t)$ from $e_a$ to $u$. Its distance to the centre is $\sin t\le\sigma/2$, so all other lines stay at distance at least $\sigma/2$ throughout. For each block, along this arc write $x=e_j^Tu(t)$ and $y=(\lambda_j e_j+b_j)^Tu(t)$. Since $x''=-x$ and $y''=-y$,
\begin{equation*}
(x^{N-1}y)''=(N-1)(N-2)x^{N-3}(x')^2y+
 2(N-1)x^{N-2}x'y'-Nx^{N-1}y .
\end{equation*}

The absolute coefficients sum to $N^2$. Both $|x|$ and $|x'|$ are at most one, and $|y|$ and $|y'|$ are bounded by the coefficient block norm. For $j\ne a$ the remaining powers of $x$ supply a factor $\varpi$.

Compare $P(u(t))$ with $1-\cos^N t$. The difference has zero initial value and derivative. The central block enters only through its change from $(1,0)$, so the absolute second derivative of the difference is at most
\begin{equation*}
N^2\|\zeta-\zeta^0\|_{\max}+2kN^2\varpi
 \le 1/256+1/(512N)\le1/64.
\end{equation*}

Thus the error is at most $\theta^2/128\le(\pi^2/512)\sin^2\theta$, whereas $1-\cos^N\theta\ge\sin^2\theta$. This proves the claim at every positive distance in the cap. At its centre equality holds.

\subsection{A Gaussian test for the polynomial}

Define the Hermite polynomials by $\exp(tx-t^2/2)=\sum_{n\ge0}H_n(x)t^n/n!$. For the standard normal density $\varphi$, expansion of $\varphi(x-t)$ gives $H_n\varphi=(-1)^n\varphi^{(n)}$. Integrating twice by parts on the two half-lines and expanding the density at zero gives
\begin{equation*}
\alpha_N=\mathbb E[H_N(X_1)|X_1|]=2\varphi^{(N-2)}(0)
 =\mu(-1)^{N/2-1}(N-3)!! .
\end{equation*}

For unit $e$ and $b\perp e$ consider
\begin{equation*}
\exp\big(te^TX+s b^TX-(t^2+s^2\|b\|^2)/2\big).
\end{equation*}

Conditioning on $u^TX$ for unit $u$ integrates out the independent transverse Gaussian. The result is the univariate generating function at $u^TX$ with parameter $t e^Tu+s b^Tu$. After pairing with $\phi_u$, its terms of total degree $N$ are $\alpha_N(t e^Tu+s b^Tu)^N/N!$. Comparing coefficients of $t^N$ and $t^{N-1}s$ gives
\begin{equation*}
\begin{aligned}
 T_{e,\lambda,b}&=\lambda H_N(e^TX)+H_{N-1}(e^TX)b^TX,\\
 \mathbb E[T_{e,\lambda,b}\phi_u]&=\alpha_N(e^Tu)^{N-1}(\lambda e+b)^Tu .
 \end{aligned}
\end{equation*}

In the mixed term both coefficients have denominator $(N-1)!$. Differentiation under the expectation is justified by Gaussian exponential moments.

The mean product of two univariate generating functions at the same normal is $\exp(ts)$, hence $\mathbb E H_j(X_1)^2=j!$. Independence and centring give
\begin{equation*}
\|T_{e,\lambda,b}\|_2^2=\lambda^2N!+\|b\|^2(N-1)! .
\end{equation*}

Using $(N-1)!!=N!/(2^{N/2}(N/2)!)$ and bounding the largest binomial coefficient below by the average gives
\begin{equation*}
\frac{N!}{\alpha_N^2}=\frac{(N-1)^2}{\mu^2}\frac{2^N}{\binom N{N/2}}
 \le\frac{(N-1)^2(N+1)}{\mu^2}\le4N^4 .
\end{equation*}

Take $T=1/\mu-\sum_a T_{e_a,\lambda_a,b_a}/\alpha_N$. Then $\mathbb E[T\phi_u]=P(u)$ and $\|T\|_2\le1/\mu+4kN^2\le8kN^2$. The teacher terms vanish, and all student masses are nonnegative. We obtain
\begin{equation*}
\tfrac12 M_2\le\mathbb E[Tg]\le8kN^2\delta,\qquad
 M_2\le C_M\delta,\qquad C_M=16kN^2 . \tag{P7}\label{P7}
\end{equation*}

\subsection{A local test near each teacher hyperplane}

For small tilts we need a coefficient tending to zero with the cutoff. Set
\begin{equation*}
p_0=1/5000,\qquad t_*=p_0\sigma/(4k),\qquad C_s=10^6,\qquad C_t=4kC_s .
\end{equation*}

We shall prove
\begin{equation*}
\sum_{a(i)=a,\ t/2<s_i\le t}r_i\le C_s\delta t^{-3/2},\qquad
 \sum_{s_i\le b_0}r_i s_i^2\le C_t\sqrt{b_0}\,\delta
 \quad(0<t,b_0\le t_*). \tag{P8}\label{P8}
\end{equation*}

Write $X=xe_a+Y$ with $x=e_a^TX$ independent of $Y\in e_a^\perp$. For any $t>0$ define $D_t=\{|e_j^TY|>2t\text{ for }j\ne a\}$. Each $e_j^TY$ for $j\ne a$ has standard deviation $s(e_j,e_a)\ge\sigma$. A union bound gives $\Pr(D_t^c)\le4kt/(\sigma\sqrt{2\pi})\le2kt/\sigma$. For $B(x)=\mathbb E_Y[1_{D_t}g(xe_a+Y)]$, conditional Cauchy-Schwarz gives $|B(x)|^2\le\Pr(D_t)\mathbb E_Y[1_{D_t}g^2]\le\mathbb E_Y[g^2]$, so $\|B\|_{L^2(\varphi)}\le\delta$. Pair it in Lebesgue measure with $t^{-2}\psi''(x/t)$, where $\psi(y)=16(y-1)^2(2-y)^2$ on $[1,2]$ and zero elsewhere. The absolute pairing is at most
\begin{equation*}
\delta\left(t^{-3}\int_1^2 |\psi''(y)|^2/\varphi(ty)\,dy\right)^{1/2}
 \le80\delta t^{-3/2}
\end{equation*}
since $|\psi''|\le32$, $2t\le1$ and $\varphi(1)>1/5$. On $D_t$ teachers are affine on $[t,2t]$. The endpoint values and first derivatives of the bump vanish, so integrating twice by parts leaves only nonnegative student contributions $2r_i|c|\mathbb E[1_{D_t}\psi(-u_i^TY/(tc))]$ for $c=u_i^Te_a\ne0$, zero otherwise. This follows from the slope jump at the root. Compact support and finite first moments justify averaging.

For a row assigned to $a$ in the shell, $c=c_i\ge\sqrt3/2$ and the unrestricted bump argument has standard deviation $s_i/(tc_i)$ in $[1/2,2]$. On $[5/4,7/4]$ its density is at least $\varphi(7/2)/2$, hence probability at least $\varphi(7/2)/4>p_0$. Indeed $\sqrt{2\pi}<13/5$ and $e^{49/8}<(68/25)^6(8/7)<470$. Removing $D_t^c$ leaves at least $p_0/2$, and $\psi\ge9/16$ there. Thus $80/[\sqrt3(9/16)(p_0/2)]\le C_s$ suffices. Sum the first estimate times $t^2$ over $t=b_0 2^{-j}$, $j\ge0$, and all groups, using $1/(1-2^{-1/2})<4$. Rows of zero tilt contribute zero to the second bound. In dimension one all shells are empty.

\typeout{==appC==}\section{Recovering the groups and finding a descent direction}\label{app:C}
This appendix proves the gradient inequality of Theorem~\ref{thm:grad} for the loss $L$, in the form $\|\nabla_ZL\|\ge G\ge c\,L^{3/4}$ for every $Z$ with $L\le\varepsilon_0$, then for the losses with a learned linear term, and derives the explicit constants of Proposition~\ref{prop:const}. Section~\ref{sub:scripts} at the end lists the inequalities checked by script.

\subsection{A quantitative cell inequality}

For any matrix $B$ of $k$ rows set
\[
 f=\mathcal DB=\sum_j\operatorname{sign}(e_j^TX)B_j^TX .
\]
We claim
\begin{equation*}
\|f\|_1\ge\nu\|B\|,\qquad h_c=\sigma/(32k),\qquad
 \nu=h_c^2/(60\sqrt k). \tag{P9}\label{P9}
\end{equation*}

Fix $a$, use the previous decomposition $X=xe_a+Y$, and restrict $Y$ to $D_{h_c}$, of probability at least $15/16$. Write $B_a=\lambda e_a+v$ with $v\perp e_a$. For $|x|\le h_c$ and such $Y$,
\begin{equation*}
f(xe_a+Y)=C(Y)+xD(Y)+\lambda|x|+\operatorname{sign}(x)v^TY
\end{equation*}
almost everywhere, since other signs are fixed. On $[-1,1]$ use
\begin{equation*}
P_o(z)=\operatorname{sign}(z)-3z/2,\qquad P_e(z)=|z|-1/2.
\end{equation*}

Both have absolute value at most one and annihilate $1,z$ in Lebesgue measure. Parity separates the last two terms, with $\int P_o\operatorname{sign}=1/2$ and $\int P_e|z|=1/6$ over this interval. For each fixed $Y\in D_{h_c}$, $\int |f|\varphi(x)dx$ dominates $\varphi(1)$ times the absolute Lebesgue pairing on $[-h_c,h_c]$ with either $P_o(x/h_c)$ or $P_e(x/h_c)$. Taking the absolute value before averaging gives
\begin{equation*}
\|f\|_1\ge \tfrac15\tfrac{h_c}2\mathbb E[1_{D_{h_c}}|v^TY|]\ge h_c\|v\|/20,
 \qquad
 \|f\|_1\ge \tfrac15\tfrac{h_c^2}6\Pr(D_{h_c})|\lambda|\ge h_c^2|\lambda|/32 .
\end{equation*}

Indeed the excluded first moment is at most $\sqrt{\Pr(D_{h_c}^c)}\|v\|\le\|v\|/4$, while the full moment is $\mu\|v\|\ge3\|v\|/4$. Thus $\|B_a\|\le(20/h_c+32/h_c^2)\|f\|_1\le60h_c^{-2}\|f\|_1$. Summing squares proves \eqref{P9}, including $d=1$ where $v=0$.

\subsection{Group errors}

Now take $B_a=\sum_{a(i)=a}r_i u_i-A_a e_a$. Adding and subtracting the signed linear forms gives
\begin{equation*}
g=\mathcal D B+R,\qquad
 R=\sum_i r_i\big(\phi_{u_i}-\operatorname{sign}(e_{a(i)}^TX)u_i^TX\big)\ge0 .
\end{equation*}

Conditioning on the teacher coordinate gives $\mathbb E R=\mu\sum_i r_i(1-c_i)\le\mu M_2$. Thus $\nu\|B\|\le\|g\|_1+\|R\|_1\le\delta+\mu M_2$ by \eqref{P9}. Using \eqref{P7} and projecting each group onto $e_a$ gives
\begin{equation*}
\|B\|\le C_B\delta,\qquad C_B=(1+\mu C_M)/\nu,\qquad
 \left|\sum_{a(i)=a}r_i-A_a\right|\le\|B_a\|+M_2. \tag{P10}\label{P10}
\end{equation*}

Pointwise, including on the hyperplanes,
\begin{equation*}
g(x)\ge-\sum_a|B_a^Tx|. \tag{P11}\label{P11}
\end{equation*}

For any nonnegative integrable function $q$ of a projection onto a line or plane, positively homogeneous of degree one, we have
\begin{equation*}
\mathbb E[|v^TX|q]\le C_P\|v\|\mathbb E q,\qquad C_P=3\mu. \tag{P12}\label{P12}
\end{equation*}

The independent transverse component costs at most $\mu\|v\|\mathbb E q$. Bound the parallel component by $\|v\|$ times the projected radius $R'$. Independence of radius and direction and homogeneity give $\mathbb E[R'q]/\mathbb E q=\mathbb E[(R')^2]/\mathbb E R'$ when $\mathbb E q>0$. This is $1/\mu$ on a line and $2\mu$ on a plane, the latter by integrating the density $s e^{-s^2/2}$ for $s>0$. Both are at most $2\mu$. Using these projections keeps the bound independent of $d$.

\subsection{The direction towards a fit}

Choose in this order
\begin{equation*}
\begin{aligned}
&C_Q=2\mu C_t C_P\sqrt k C_B,\qquad b_0=\min(t_*,1/(4C_Q^2)),\\
&D_0=C_B+C_M(1+b_0^{-2}),\qquad
 \Delta_0=\min(1,A_-/(2D_0)).
\end{aligned}
\end{equation*}

Suppose $\delta\le\Delta_0$. Keep $I_a=\{i:a(i)=a,\ s_i\le b_0\}$ with mass $R_a=\sum_{i\in I_a}r_i$. Discarded mass is at most $M_2/b_0^2$, hence $|R_a-A_a|\le D_0\delta\le A_a/2$ by \eqref{P10}. Form $\mathbf W'$ with rows $w_i'=r_i(A_a/R_a)e_a$ on $I_a$ and zero elsewhere. This gives an absolute-value fit. Splitting at $e_a$ and using $\|u_i-e_a\|^2=2(1-c_i)\le2s_i^2$ gives
\begin{equation*}
\begin{aligned}
 \sum_{r_i>0}\|w_i-w_i'\|^2/r_i
 &\le(b_0^{-2}+4)M_2+2\sum_a(R_a-A_a)^2/R_a\\
 &\le C_D\delta,\qquad C_D=(b_0^{-2}+4)C_M+2kD_0 .
 \end{aligned} \tag{P13}\label{P13}
\end{equation*}

Here we used $|R_a-A_a|\le A_a/2\le R_a$, so $(R_a-A_a)^2/R_a\le D_0\delta$.

The derivative of the student output along $\mathbf W-\mathbf W'$ on active rows is $g+Q$, where
\begin{equation*}
Q=\sum_a\sum_{i\in I_a}r_i(A_a/R_a)q_i,\qquad
 q_i=\phi_{e_a}-\operatorname{sign}(u_i^TX)e_a^TX\ge0 .
\end{equation*}

Indeed $D_{u_i}w_i=\phi_{w_i}$ and the targets sum in output to the teacher. Conditioning on the student coordinate now gives $\mathbb E q_i=\mu(1-c_i)\le\mu s_i^2$. Each $q_i$ depends only on the projection onto $\operatorname{span}\{u_i,e_a\}$. Applying \eqref{P11} and \eqref{P12} to each term, and using \eqref{P10} and \eqref{P8}, gives
\begin{equation*}
\mathbb E[gQ]\ge-C_P\sqrt k C_B\delta\,\mathbb E Q,\qquad
 \mathbb E Q\le2\mu C_t\sqrt{b_0}\,\delta .
\end{equation*}

Here $A_a/R_a\le2$. The choice of $b_0$ gives
\begin{equation*}
\mathbb E[gQ]\ge-C_Q\sqrt{b_0}\,\delta^2\ge-\delta^2/2 .
\end{equation*}

Weighted Cauchy-Schwarz and \eqref{P13} give
\begin{equation*}
G\sqrt{C_D\delta}\ge\sum_{r_i>0}\langle d_i,w_i-w_i'\rangle
 =\delta^2+\mathbb E[gQ]\ge\delta^2/2 .
\end{equation*}

Thus the direction towards the fit has negative derivative at positive loss. Dividing and using $\delta=\sqrt{2L}$ gives $G\ge c_L L^{3/4}$ with $c_L=2^{-1/4}/\sqrt{C_D}$. At zero loss the inequality is immediate.

\subsection{The gradient with a learned linear term}

Restore the original signs. The absolute-value estimates are unchanged because $D_{-u}=-D_u$. For either choice in \eqref{P3}, $\mathcal E\le\Delta_0^2/8$ gives $\delta^2\le8\mathcal E\le\Delta_0^2$, $\|\beta\|\le1$ and, by \eqref{P1},
\begin{equation*}
S\le S_*:=kA_++1/\mu\le W+1\le2W .
\end{equation*}

By \eqref{P4}, $\|\beta\|\le\|\nabla\mathcal E\|$ and
\begin{equation*}
\tau^2 c_L L^{3/4}\le\tau^2\|\nabla L\|
 \le\|\nabla_Z\mathcal E\|+2\rho\sqrt S\,\|\beta\|
 \le(1+\sqrt{2W})\|\nabla\mathcal E\| .
\end{equation*}

Subadditivity gives $\mathcal E^{3/4}\le L^{3/4}+\|\beta\|$, since $\|\beta\|^{3/2}\le\|\beta\|$. As $c_L\le1$, $\tau^{-2}\le4$ and $4(1+\sqrt{2W})+1\le16\sqrt W$, we obtain
\begin{equation*}
\|\nabla\mathcal E\|\ge\frac{c_L}{16\sqrt W}\mathcal E^{3/4}. \tag{P14}\label{P14}
\end{equation*}

For $(1,0)$ put $G_y=(G^2+\|y\|^2)^{1/2}$. By \eqref{P2}, $G_y\le\|\nabla\mathcal E\|\le2G_y$. Also $c_L\mathcal E^{3/4}\le G+\|y\|\le2G_y$, so \eqref{P14} holds with $G_y$ on the left. On $y=0$ this gives the bound for $G$.

\subsection{Polynomial bounds in the teacher data}

Use $1\le k\le H$, $N\le514H^3$, $\mu<1$, $C_P<3$ and $C_t\le2^{22}H$. In sequence,
\begin{equation*}
\begin{aligned}
 C_M&\le16\cdot514^2 H^7\le2^{23}H^7,\\
 \nu^{-1}&=60\cdot32^2 H^2\sqrt k\le2^{16}H^3,\\
 C_B&\le2^{24}H^7\cdot2^{16}H^3=2^{40}H^{10},\\
 C_Q&\le6\cdot2^{22+40}H^{12}\le2^{65}H^{12},\\
 b_0^{-1}&=\max(20000H,4C_Q^2)\le2^{132}H^{24},\\
 D_0&\le2^{40}H^{10}+2^{23+265}H^{55}\le2^{289}H^{55},\\
 C_D&\le(4+2k)D_0\le6kD_0\le2^{292}H^{56}.
 \end{aligned}
\end{equation*}

Both entries in the minimum defining $\Delta_0$ are at least $2^{-290}lH^{-55}$, and $c_L\ge2^{-147}H^{-28}$. Thus
\begin{equation*}
\Delta_0^2/8\ge2^{-583}l^2H^{-110}\ge\varepsilon_0,\qquad
 c_L/(16\sqrt W)\ge2^{-151}H^{-28}/\sqrt W\ge c .
\end{equation*}

This proves Theorem~\ref{thm:grad} and the gradient claims for both losses with a learned linear term.

\subsection{Inequalities checked by script}\label{sub:scripts}
The script \texttt{check\_constants.py} in \cite{laif} checks the following in exact rational arithmetic, with interval enclosures for logarithms and powers. The checks are finite computations, on the values stated. They do not replace the estimates of Appendices~\ref{app:B} and~\ref{app:C}, which are proved for all parameters. The script \texttt{check\_rate.py} and the program \texttt{check\_threshold.cpp} are illustrations and are described in Section~\ref{sec:overview}.

\medskip\noindent\textbf{(a) Fixed numerical constants} (function \texttt{fixed\_constants}), using $25/8<\pi<22/7$ and $8/3<e<68/25$.
\begin{itemize}
\item The inequality $(3/4)^2<7/11$ and the identity $2/(25/8)=(4/5)^2$, so that $3/4<\mu<4/5$ for $\mu=\sqrt{2/\pi}$.
\item The inequalities $(8/3)^{32}>1024\cdot514^3$, used for $kN^3\varpi\le2^{-10}$ in Appendix~\ref{app:B}.
\item The inequalities $2\cdot(22/7)<(13/5)^2$, so that $\sqrt{2\pi}<13/5$; $(13/5)^2(68/25)<25$, so that $\varphi(1)=(2\pi e)^{-1/2}>1/5$, used before \eqref{P8} and in \eqref{P9}; and $4\cdot\frac{13}5\,(68/25)^6\,\frac87<5000$, used for $\varphi(7/2)/4>p_0=1/5000$ in \eqref{P8}.
\item The inequalities $32^2\cdot5<80^2$, used for the constant $80$ in the pairing bound before \eqref{P8}.
\item The inequalities $(5/3)^2<3$ and $80<10^6\cdot\frac53\cdot\frac9{16}/10000$, used for $80/[\sqrt3\,(9/16)(p_0/2)]\le C_s$ with $C_s=10^6$.
\item The inequalities $1/2<(3/4)^2$, so that $\mu^2>1/2$ and $1/\mu<2\mu$, used in \eqref{P12}; and $\frac15\cdot\frac12\cdot(\frac34-\frac14)=\frac1{20}$ and $\frac15\cdot\frac16\cdot\frac{15}{16}=\frac1{32}$, used in \eqref{P9}.
\item The inequalities $(3/2)^2\ge2$ and $4(1+3/2)+1\le16$, used for $4(1+\sqrt{2W})+1\le16\sqrt W$ in \eqref{P14}.
\item For $N\in\{2,4,8,32,512,2048,8192\}$: $(N-1)^2 2^N/\binom N{N/2}\le(N-1)^2(N+1)$ and $\frac{16}9\cdot(N-1)^22^N/\binom N{N/2}\le4N^4$. This is the bound $N!/\alpha_N^2\le4N^4$ of Appendix~\ref{app:B} for these values of $N$ only; the general case is proved there.
\end{itemize}

\medskip\noindent\textbf{(b) The chain of scalar bounds} (function \texttt{scalar\_bounds}). For every $k\in\{1,2,3,7,16,101,4096,10^6,10^{12}\}$, every $\sigma=1/m'$ with $m'\in\{1,2,3,10,10^3,10^{10},10^{30}\}$ (only $\sigma=1$ for $k=1$) and every pair $A_-\le A_+$ from $\{10^{i}:i\in\{-60,-12,-1,0,1,12,60\}\}$, with $H=k/\sigma$, $W=1+kA_+$, $N$ computed from its definition by enclosure of the logarithm, and $\varpi$ replaced by the larger number $(3/(8H))^{32}$, the script asserts:
\begin{itemize}
\item The inequalities $512\le N\le514H^3$, $N$ even, $2(N-3)\ge N$, $N\le512H\sigma^{-2}+2$;
\item The inequalities $kN^3\varpi\le514^3H^{10}\varpi\le1/1024$;
\item The inequalities $\|K\|_{\max\to\max}\le k(1+N)\varpi\le1/(512N^2)$, and with $\mathrm{err}=\|K\|/(1-\|K\|)$: $1+\mathrm{err}\le2$, $\mathrm{err}\le1/(256N^2)$ and $N^2(\mathrm{err}+2k\varpi)\le1/64$;
\item The inequalities $(22/7)^2/512<1/2\le1-2k\varpi$; $(N-1)^2(N+1)\cdot\frac{16}9\le4N^4$; $\frac43+4kN^2\le8kN^2$;
\item with $\mu$ replaced by $4/5$, $t_*=\sigma/(20000k)$, $h_c=\sigma/(32k)$, and $\lceil\sqrt k\rceil$ for $\sqrt k$: $2kt_*/\sigma=1/10000$, $2kh_c/\sigma=1/16$, $20/h_c+32/h_c^2\le60/h_c^2$, and the definitions $C_M=16kN^2$, $C_t=4k\cdot10^6$, $\nu^{-1}=60\lceil\sqrt k\rceil/h_c^2$, $C_B=(1+\mu C_M)\nu^{-1}$, $C_Q=6\mu^2C_tC_B\lceil\sqrt k\rceil$, $b_0^{-1}=\max(1/t_*,4C_Q^2)$, $D_0=C_B+C_M(1+b_0^{-2})$, $\Delta_0=\min(1,A_-/(2D_0))$, $C_D=(b_0^{-2}+4)C_M+2kD_0$;
\item The inequalities $2D_0\Delta_0\le A_-$, $C_D\le(4+2k)D_0\le6kD_0$;
\item The inequalities $C_t\le2^{22}H$, $C_M\le2^{23}H^7$, $\nu^{-1}\le2^{16}H^3$, $C_B\le2^{40}H^{10}$, $C_Q\le2^{65}H^{12}$, $b_0^{-1}\le2^{132}H^{24}$, $D_0\le2^{289}H^{55}$, $C_D\le2^{292}H^{56}$;
\item with $\varepsilon_0=l^2/(2^{584}H^{110})$, $c^2=1/(2^{304}H^{56}W)$ and $\eta_0=1/(1024W^2)$: $\Delta_0\ge l/(2^{290}H^{55})$, $8\varepsilon_0\le\Delta_0^2$, $2\varepsilon_0\le1$, $c_L^4=1/(2C_D^2)\ge1/(2^{588}H^{112})$, $c^4\,16^4W^2\le c_L^4$, and $\min(1,1/A_+)/(2k)\le1/W\le1$;
\item with $S=kA_++4/3$ and $B_0=8W$, for both $(\tau,\rho)\in\{(1,0),(1/2,1/2)\}$: $S\le W+1\le2W$; $y:=1+\rho(S+kA_+)\le2W$ and $S+y^2\le(4W)^2$; $B_0^2+kA_+\le65W^2$; $D_b=B_0+\rho(B_0^2+kA_+)$ satisfies $4\rho D_b\le81W^2$; $(1+2\rho B_0)^2\le81W^2$; $K_0=12\tau^2(B_0^2+kA_+)+(1+2\rho B_0)^2+4\rho D_b\le942W^2$ and $\eta_0K_0\le1$; $2(\tau^2+\rho)\le3$; $6\eta_0\le1$; $4W>\eta_0$ and $18\eta_0^2W\le(4W-\eta_0)^2$; $1024\,\eta_0W^2=1$; $\eta_0(4kA_++1+4\rho^2kA_+)\le1$.
\end{itemize}
These are the inequalities used in the polynomial bounds at the end of Appendix~\ref{app:C} and in Appendix~\ref{app:D}, in particular in \eqref{P18} and in the choice $\eta_0=1/(1024W^2)$.

\medskip\noindent\textbf{(c) The interpolating polynomial for nearly parallel teachers} (function \texttt{interpolation}), in the plane $d=2$ with unit vectors given by rational points. The teacher sets are one line ($\sigma=1$); two lines at a small angle (the unit vectors obtained from the parameters $0$ and $1/m'$, $m'\in\{8,101,10^3,10^5\}$), with $\sigma$ the sine of the angle; and three lines (the two previous ones and a third line with parameter $-1/m'$). For each set the script asserts $1-(e_a^Te_j)^2\ge\sigma^2$, computes $N$, encloses the matrix $K$ of Appendix~\ref{app:B} in the coordinate maximum norm, and asserts $2\|K\|\le1/(512N^2)$ and, for the blocks $(\lambda_a,b_a)$ of $\zeta=(I+K)^{-1}\zeta^0$ (enclosed with the tail $\|K\|^2/(1-\|K\|)$ of the geometric series), that $|\lambda_a|+|b_a|\le2$ and $|\lambda_a-1|+|b_a|\le1/(256N^2)$. It asserts that $P$ and its spherical gradient vanish at $\pm e_a$ up to an enclosure error below $10^{-60}$, and that $P(u)\ge\frac12\min_as(u,e_a)^2$ up to the enclosure error at the points obtained by rotating each $e_a$ by the parameters $\pm t$ for $t\in\{\sigma/10^{20},1/N,1/\sqrt N,\sigma/9,\sigma/4,\sigma/3,\sigma/2,1/2,1\}$ (points on a teacher line are skipped), where both cases $s(u,\cdot)<\sigma/2$ and $s(u,\cdot)\ge\sigma/2$ occur. This checks the claim $P\ge\frac12\min_as^2$ of Appendix~\ref{app:B} at these points only.

\typeout{==appD==}\section{Smoothness and training}\label{app:D}
This appendix proves Theorem~\ref{thm:train}, the training part of Theorem~\ref{thm:relu} and the remaining part of Proposition~\ref{prop:const}. From every start with $L(0)\le\varepsilon_0$, gradient flow exists uniquely for all $t\ge0$. We use $t$ for flow time and $t=n\eta$ after $n$ gradient descent steps of any fixed size $0<\eta\le\eta_0$. The statement proved is that both methods satisfy, for positive initial loss,
\begin{equation*}
 L(t)\le\big[L(0)^{-1/2}+a\,t\big]^{-2},\qquad
 a=c^2/2\ \text{for flow},\qquad a=c^2/4\ \text{for descent}, \tag{P5}\label{P5}
\end{equation*}
that a zero loss stays zero, and that both paths converge to a fit with remaining length at most $8L(t)^{1/4}/c$. In particular $L(t)\le\max(L(0),a^{-2})/(1+t)^2$. A bound in the iteration number alone may have a prefactor depending on $\eta$. The same holds for the losses $\ell$ and $\mathcal E$ with a learned linear term (see the end of this appendix).

We give a local Lipschitz bound for the gradient, including across zero rows. For unit $u,v$ let $U$ be the event of sign disagreement and $\theta$ their angle. Then
\begin{equation*}
\Pr(U)=\theta/\pi\le\|u-v\|/2,\qquad
 \mathbb E[1_U(h^TX)^2]\le2\Pr(U)\|h\|^2. \tag{P15}\label{P15}
\end{equation*}

On their plane the angle is uniform and independent of radius, whose second moment is two. The two sectors have total angle $2\theta$, and $\theta/\pi\le\sin(\theta/2)$. Bound the planar component by the radius times the projected norm. The transverse component is independent and centred, so the mixed term vanishes. The collinear cases follow directly. Squaring the derivative difference, or pairing it with $\phi_w$ and using Cauchy-Schwarz on $U$, gives
\begin{equation*}
\|D_u-D_v\|_{\rm op}^2\le8\Pr(U),\qquad
 \|(D_u^*-D_v^*)\phi_w\|\le4\Pr(U)\|w\|\le2\|u-v\|\|w\| . \tag{P16}\label{P16}
\end{equation*}

On $\|Z\|,\|\widetilde Z\|\le B_0$ the output derivative has norm at most $2B_0$ by rowwise Cauchy-Schwarz. Integrating on the segment bounds the output difference by $2B_0\|Z-\widetilde Z\|$. Changing just the residual in the gradient therefore costs at most $4B_0^2\|Z-\widetilde Z\|$. For a fixed residual $g_{\widetilde Z}$ put $D=B_0^2+A$. The map $p(u)=U_uD_u^*g_{\widetilde Z}$ has norm at most $2D$ and Lipschitz constant $6D$ by \eqref{P16} and $\|uu^T-vv^T\|_{\rm op}\le2\|u-v\|$. For $s,t\ge0$ use
\begin{equation*}
\|su-tv\|^2=(s-t)^2+st\|u-v\|^2.
\end{equation*}

Splitting the difference $sp(u)-tp(v)$ using the smaller radius for the angular term gives a Lipschitz bound $8D$ for each row, including at zero. Summing in squares yields
\begin{equation*}
\|\nabla L(Z)-\nabla L(\widetilde Z)\|\le12(B_0^2+A)\|Z-\widetilde Z\|. \tag{P17}\label{P17}
\end{equation*}

Write $W_\Sigma(Z)=\sum_i w_i$. Its derivative has blocks $\sqrt{r_i}U_{u_i}$ and norm at most $2B_0$. The same smaller-radius argument with $p(u)=U_u$ gives a Lipschitz bound $4$ for each block as a function of its row. Cauchy-Schwarz across rows thus bounds the operator norm of the derivative difference by $4\|Z-\widetilde Z\|$. On the ball $\|(Z,y)\|\le B_0$ we have
\begin{equation*}
\|\beta\|\le D_b:=B_0+\rho(B_0^2+A),\qquad
 \|D\beta\|_{\rm op}\le1+2\rho B_0 .
\end{equation*}

The derivative of $\beta$ has Lipschitz constant at most $4\rho$. Subtracting the products $(D\beta)^*\beta$ at two points and using \eqref{P17} shows that the gradient of \eqref{P3} has Lipschitz constant at most
\begin{equation*}
K_0=12\tau^2(B_0^2+A)+(1+2\rho B_0)^2+4\rho D_b . \tag{P18}\label{P18}
\end{equation*}

On $\mathcal E\le\varepsilon_0$ we have $\|Z\|^2\le S_*\le W+1$ and $\|y\|\le1+\rho(S_*+kA_+)\le2W$. The product norm is at most $B_*=4W$. Use $B_0=2B_*=8W$ in \eqref{P18}. Then $B_0^2+A\le65W^2$, $1+2\rho B_0\le9W$ and $4\rho D_b\le16W+65W^2\le81W^2$, so
\begin{equation*}
K_0\le(12\cdot65+81+81)W^2=942W^2\le1024W^2.
\end{equation*}

On the sublevel,
\begin{equation*}
\|\nabla_{z_i}\mathcal E\|\le2\|z_i\|(\tau^2\delta+\rho\|\beta\|)\le3\|z_i\|,
 \qquad\|\nabla\mathcal E\|\le3\sqrt{2W}+1 .
\end{equation*}

Local Lipschitz continuity gives unique flow and continuous dependence on initial data. Since $\dot{\mathcal E}=-\|\nabla\mathcal E\|^2$, boundedness in the sublevel gives global continuation. A positive row norm stays at least $e^{-3t}$ times its starting value by the row bound. Zero rows remain zero by uniqueness.

Since $3\sqrt{2W}+1\le6W$, the stated $\eta_0=1/(1024W^2)$ satisfies $\eta_0\le\min(1/6,B_* /(3\sqrt{2W}+1),1/K_0)$. Every fractional update from the sublevel stays in the larger ball and retains at least half the norm of each active row. Integrating the Lipschitz estimate along the step gives
\begin{equation*}
\mathcal E^+\le\mathcal E-\eta(1-K_0\eta/2)\|\nabla\mathcal E\|^2
 \le\mathcal E-\tfrac\eta2\|\nabla\mathcal E\|^2. \tag{P19}\label{P19}
\end{equation*}

Induction preserves the sublevel and zero rows. On $y=0$ for $(1,0)$ the two methods reduce exactly to training $L$.

At positive loss \eqref{P14} gives $(\mathcal E^{-1/2})'\ge c^2/2$ in flow. Convexity of $x^{-1/2}$ and \eqref{P19} give an increment at least $\eta\|\nabla\mathcal E\|^2/(4\mathcal E^{3/2})\ge\eta c^2/4$ for a step ending at positive loss. Integration or summation gives \eqref{P5} with $\mathcal E$ throughout, since a fit has zero gradient. Solving this bound for $n$ gives the stated step count. The denominator before squaring is at least $(1+t)\min(\mathcal E(0)^{-1/2},a)$.

In flow $-(\mathcal E^{1/4})'\ge(c/4)\|\nabla\mathcal E\|$. For descent, concavity of $x^{1/4}$ gives
\begin{equation*}
\mathcal E^{1/4}-(\mathcal E^+)^{1/4}
 \ge \tfrac{\eta}{8}\mathcal E^{-3/4}\|\nabla\mathcal E\|^2
 \ge \tfrac{c}{8}\eta\|\nabla\mathcal E\|
\end{equation*}
from any positive loss. Thus the remaining length from any time or iterate is at most $8\mathcal E^{1/4}/c$. Completeness and continuity give convergence to a fit. This proves Theorem~\ref{thm:train} and the upper training bounds for both models with linear terms, completing the proof of Proposition~\ref{prop:const}.

\typeout{==appE==}\section{The tangent space and sharpness of the exponent}\label{app:E}
Appendices~\ref{app:E} and~\ref{app:F} prove Theorem~\ref{thm:opt} and the optimality part of Theorem~\ref{thm:relu}. We state the precise form that is proved. Recall $Z_*=(\sqrt{A_a}e_a)_{a=1}^k$, the rows of the fit with teacher rows $\sqrt{A_a}e_a$, and $\mathcal E$ from \eqref{P3}.

\begin{proposition}[Precise form of Theorem~\ref{thm:opt}]\label{prop:opt-precise}
Suppose $d\ge2$ and $m\ge k+1$. For every teacher as in Section~\ref{sec:setting} the smallest possible exponent in Theorem~\ref{thm:grad} is $3/4$, even in a neighbourhood of the fit with rows $Z_*$ and zero padding. This is a local assertion at that fit and a worst-case assertion over the sublevel.

There is a uniform $r_*>0$ such that for each $0<r_0\le r_*$ there is a unit vector $u_0$ for which gradient flow from
\[
 Z(0)=(Z_*,\sqrt{r_0}u_0,0,\ldots,0)
\]
satisfies for all $t\ge0$
\begin{equation*}
 \frac{c_1}{(r_0^{-1}+t)^2}\le L(t)\le\frac{C_1}{(r_0^{-1}+t)^2},\qquad
 r_{k+1}(t)\ge\frac{1}{r_0^{-1}+C_2 t}. \tag{P6}\label{P6}
\end{equation*}
For each allowed constant step there is such a direction for descent at all $t=n\eta$. The direction may depend on the method, the step and $r_0$. No assertion is made about the proportion of such directions. For $k\ge2$ all rows, and $b-b_*$ when a linear term is present, can stay in the teacher span. Rewriting the lower bound as $c'/(1+t)^2$ allows $c'=c_1\min(1,r_0)^2$. Dependence on the start is necessary already at $t=0$.
\end{proposition}

\begin{proposition}[Precise form of the optimality part of Theorem~\ref{thm:relu}]\label{prop:relu-precise}
For the student and teacher of Theorem~\ref{thm:relu} the half mean square satisfies
\[
 \ell(Z,b)=\tfrac12\mathbb E(f(X)-f_*(X))^2=L(Z)/4+\|\beta\|^2/2,\qquad
 \beta=b-b_*+\tfrac12\Big(\sum_iw_i-\sum_av_a\Big).
\]
For $\ell\le\varepsilon_0$ we have $\|\nabla_{(Z,b)}\ell\|\ge c\,\ell^{3/4}$, and Theorem~\ref{thm:train} holds with $\ell$ throughout. For $d\ge2$ and $m\ge k+1$ the exponent is optimal at the padded fit $(Z_*,b_*)$, and \eqref{P6} holds with $\ell$ for starts of the indicated form with $b(0)=b_*$. The quantifiers on starts and steps are the same as in Proposition~\ref{prop:opt-precise}.
\end{proposition}

For absolute values with a learned linear term the same statements hold for the total loss $\mathcal E$ with $(\tau,\rho)=(1,0)$, using $(G^2+\|y\|^2)^{1/2}$ and the full gradient in the gradient comparison. One takes $b=b_*$ at the specified fit and in the slow starts.

Work with \eqref{P3}, taking the first $k$ rows and $y$ as the main parameters. Let $h=(h_Z,h_y)$ be their displacement from $(Z_*,0)$ and let $\mathcal R_0(h)$ be the residual without extra rows. For $T_a=\sqrt{A_a}U_{e_a}$ put
\begin{equation*}
J_0 h_Z=\mathcal D((T_a h_{Z,a})_a),\qquad
 J h=D\mathcal R_0(0)h=
 \left(\tau J_0 h_Z,\ h_y+\rho\sum_a T_a h_{Z,a}\right),
 \qquad M=J^*J .
\end{equation*}

By \eqref{P9} and $\|\cdot\|_2\ge\|\cdot\|_1$,
\begin{equation*}
\nu\sqrt{A_-}\|h_Z\|\le\|J_0 h_Z\|_2\le2\sqrt{kA_+}\|h_Z\|.
\end{equation*}

The sum of the $T_a h_{Z,a}$ has norm at most $2\sqrt{kA_+}\|h_Z\|$. Thus $\|h_Z\|\le C\|Jh\|$ from the first component and $\|h_y\|\le C\|Jh\|$ from the second. There are uniform $0<\lambda\le\Lambda$ with $\lambda I\preceq M\preceq\Lambda I$. In particular
\begin{equation*}
\|J\|_{\rm op}^2\le4kA_++1+4\rho^2 kA_+\le5W,
\end{equation*}
by Cauchy-Schwarz on the second component. We take $\Lambda=1024W^2$ so that $\eta_0\Lambda=1$.

For $\|h\|\le\min(1,\sqrt{A_-}/2)$,
\begin{equation*}
D\mathcal R_0(h)=J+O(\|h\|^{1/2}),\qquad
 \mathcal R_0(h)=Jh+O(\|h\|^{3/2}). \tag{P20}\label{P20}
\end{equation*}

Indeed normalization of each main row is Lipschitz there, since its norm is bounded below by $\sqrt{A_-}/2$. The derivative blocks of the raw row map are Lipschitz by Appendix~\ref{app:D}. Multiplying by the sign derivatives and using \eqref{P16} gives the first estimate in operator norm after summing over $k$ rows. Integration along the segment gives the second in the residual norm.

The residual contribution of an extra row $\sqrt r\,u$ is $r\Phi(u)$, where for arbitrary $w$ we put
\begin{equation*}
\Phi(w)=(\tau\phi_w,\rho w),\qquad
 D\Phi(u)v=(\tau D_u v,\rho v)\quad(\|u\|=1).
\end{equation*}

In particular $D\Phi(u)u=\Phi(u)$. Define
\begin{equation*}
P_J=JM^{-1}J^*,\qquad a(u)=M^{-1}J^*\Phi(u),\qquad
 \xi(u)=(I-P_J)\Phi(u),\qquad \mathcal H(u)=\|\xi(u)\|^2 .
\end{equation*}

The normal equations give $J^*\xi=0$ and $P_J$ is the orthogonal projection onto the range of $J$. Since $h_y$ is free, that range is $\operatorname{ran}J_0\oplus\mathbb R^d$. Hence, with $P_0$ the projection onto $\operatorname{ran}J_0$,
\begin{equation*}
\xi(u)=(\tau(I-P_0)\phi_u,0),\qquad
 \mathcal H(u)=\langle\xi(u),\Phi(u)\rangle=\tau^2\|(I-P_0)\phi_u\|_2^2 . \tag{P21}\label{P21}
\end{equation*}

This eliminates the odd part in the projection while retaining its effect on the dynamics. For $(1,0)$ the $y$ component of $a(u)$ vanishes.

Suppose $d\ge2$. Choose a subspace $E$ containing the teachers, of dimension $\max(2,\dim\operatorname{span}\{e_a\})$. Both methods preserve rows and $y$ in $E$. Indeed reflection fixing $E$ preserves the loss when applied to all rows and $y$, by Gaussian invariance, and the gradient at a fixed point of the reflection is also fixed. The same reflection acts on residuals by changing the Gaussian argument and reflecting the vector component. It commutes with the tangent construction, so uniqueness of the least-squares solution gives $a(u)$ in $E$ row by row for $u\in E$. Equivalently, transverse tangent terms in the first component are orthogonal to functions of the projected Gaussian by conditional centring.

Let $\mathcal H_*$ be the maximum of $\mathcal H$ on the unit sphere of $E$. The continuous function $\mathcal H$ vanishes on teacher lines, where a radial tangent gives $\phi_u$. The polynomial test from Appendix~\ref{app:B} gives a quantitative bound elsewhere. The differentiable function
\begin{equation*}
w\longmapsto\mathbb E[T\phi_w]=\|w\|P(w/\|w\|)\qquad(w\ne0)
\end{equation*}
is nonnegative and vanishes at every teacher. Its derivative there is zero, so $T\perp\operatorname{ran}J_0$. By Cauchy-Schwarz and the norm bound in Appendix~\ref{app:B}, $\mathcal H(u)\ge\tau^2P(u)^2/(8kN^2)^2$, positive off the teacher lines. On any unit circle in $E$ the fraction with $|e_a^Tu|>\cos(\pi/(4k))$ is at most $1/(2k)$, since the projection of $e_a$ onto the circle's plane has norm at most one. Some direction avoids all these arcs and has $P(u)\ge\sin^2(\pi/(4k))/2$. As $\tau\ge1/2$,
\begin{equation*}
\mathcal H_*\ge h_*:=\frac{\sin^4(\pi/(4k))}{16(8kN^2)^2}>0 . \tag{P22}\label{P22}
\end{equation*}

To prove sharpness of the exponent take a maximizing $u$, main displacement $h=-ra(u)$ and one extra row $\sqrt r\,u$, with any remaining rows zero. The inverse bound on $M$ gives $\|a(u)\|\le C$. By \eqref{P20},
\begin{equation*}
\mathcal R=r\xi(u)+O(r^{3/2}),\qquad
 \nabla_h\mathcal E=(J+O(\sqrt r))^*\mathcal R=O(r^{3/2}).
\end{equation*}

Here $J^*\xi=0$. The extra gradient is $\sqrt r\,U_u D\Phi(u)^*\mathcal R$, of norm at most $2\sqrt r\,\|\mathcal R\|$. By \eqref{P22} the loss is bounded above and below by positive multiples of $r^2$. The gradient is therefore of order $r^{3/2}$ by \eqref{P14} and the upper estimates. For every $\alpha<3/4$ the ratio $\|\nabla\mathcal E\|/\mathcal E^\alpha$ tends to zero as $r\downarrow0$. These points converge to the specified padded fit. For the absolute-value network they have $y=0$, so they also prove sharpness in the original coordinates.

\typeout{==appF==}\section{A lower rate for the whole trajectory}\label{app:F}
This appendix proves \eqref{P6}: one start for which the loss stays above a multiple of $(r_0^{-1}+t)^{-2}$ at all times. Together with Theorem~\ref{thm:train} this completes the proof of Proposition~\ref{prop:opt-precise} and Proposition~\ref{prop:relu-precise}.

We continue to use both choices in \eqref{P3}. Start with $h(0)=0$ and one extra row $\sqrt{r_0}u_0$ with $u_0$ on the unit sphere of $E$. Further rows stay zero. Write the moving row as $\sqrt r\,u$. The initial loss is $(\tau^2+\rho^2)r_0^2/2$. For all sufficiently small $r_0>0$, Appendix~\ref{app:D} bounds the total length by $C\sqrt{r_0}$ and keeps the extra row nonzero at finite times. Thus uniformly in $u_0$ and in time,
\begin{equation*}
0<r\le C_R r_0,\qquad \|h\|\le C\sqrt{r_0}. \tag{P23}\label{P23}
\end{equation*}

In particular \eqref{P20} applies. For every allowed step $\eta\Lambda\le1$ by Appendix~\ref{app:E}.

The functions $a,\xi$ are bounded and Lipschitz on the sphere, since $\|\phi_u-\phi_v\|_2\le\|u-v\|$. With $P_u=I-uu^T$ the spherical gradient is
\begin{equation*}
\nabla_S \mathcal H(u)=2P_u D\Phi(u)^*\xi(u). \tag{P24}\label{P24}
\end{equation*}

This follows by differentiating the squared norm and using $P_J\xi=0$. For $u\in E$ this gradient belongs to $E$ by reflection. It is bounded and H\"older continuous of exponent $1/2$ by \eqref{P16}. Extending $\mathcal H$ to $x\mapsto \mathcal H(x/\|x\|)$ near the sphere multiplies the spherical gradient by $1/\|x\|$ at the normalized direction. Integrating along short chords gives
\begin{equation*}
\mathcal H(v)-\mathcal H(u)=\langle\nabla_S \mathcal H(u),v-u\rangle+O(\|v-u\|^{3/2}) . \tag{P25}\label{P25}
\end{equation*}

\subsection{Tracking the main parameters}

Put $p=h+ra(u)$. We prove
\begin{equation*}
\|h\|\le Cr,\qquad \|p\|\le Cr(e^{-\gamma t}+\sqrt r),\qquad \gamma=\lambda/2. \tag{P26}\label{P26}
\end{equation*}

The exponential term accounts for the initial displacement from the projected solution.

While $\|h\|\le Kr$ for a fixed $K$, \eqref{P20} and $J^*\xi=0$ give
\begin{equation*}
\mathcal R=Jp+r\xi(u)+O_K(r^{3/2}),\qquad
 \nabla_h\mathcal E=Mp+O_K(r^{3/2}),\qquad \|\mathcal R\|\le C_K r. \tag{P27}\label{P27}
\end{equation*}

Indeed $\|p\|\le(K+\sup\|a\|)r$ and the derivative error times the residual is $O_K(r^{3/2})$. Put $d_u=D\Phi(u)^*\mathcal R$ and $v=U_u d_u$. The extra gradient is $\sqrt r\,v$. Taking radial and tangential components in flow gives exactly
\begin{equation*}
\dot r=-4r\langle\mathcal R,\Phi(u)\rangle,\qquad \dot u=-P_u d_u . \tag{P28}\label{P28}
\end{equation*}

In descent the new row is $\sqrt r(u-\eta v)$. Squaring and normalizing give
\begin{equation*}
r^+/r=1-4\eta\langle\mathcal R,\Phi(u)\rangle+\eta^2\|v\|^2,\qquad
 u^+-u=-\eta P_u d_u+O_K(\eta^2 r^2). \tag{P29}\label{P29}
\end{equation*}

The derivative of normalization at $u$ is $P_u$ and its second derivative is uniformly bounded within distance $1/2$ of $u$, by differentiating $x/\|x\|$. Here $\eta\|v\|\le1/2$ by the row bound in Appendix~\ref{app:D}.

Thus $|\dot r|\le C_Kr^2$ and $\|\dot u\|\le C_Kr$, with the same bounds times $\eta$ for step differences. The change in $ra(u)$ per unit time is $O_K(r^2)$ by the product rule and bounded derivative of $a$, or by differencing and using its Lipschitz bound. Hence
\begin{equation*}
\dot p=-Mp+O_K(r^{3/2}),\qquad
 p^+=(I-\eta M)p+O_K(\eta r^{3/2})
\end{equation*}
for the respective methods. Since $\eta\Lambda\le1$, the linear step satisfies $\|I-\eta M\|_{\rm op}\le1-\eta\lambda$.

For $s=1,3/2$ let $y_s=\|p\|/r^s$. In flow differentiation gives
\begin{equation*}
D^+y_s\le(-\lambda+C_Kr)y_s+C_Kr^{3/2-s},
\end{equation*}
where $D^+$ denotes the upper right derivative, using $\|\dot p\|$ for the norm derivative at zero. In descent $r^+/r\ge1-C_K\eta r$ gives, for small $r_0$ by \eqref{P23},
\begin{equation*}
y_s^+\le(1+C_K\eta r)\big[(1-\eta\lambda)y_s+C_K\eta r^{3/2-s}\big].
\end{equation*}

This uses the bound on $h$ only at the old iterate. Fix a uniform bound $B\ge\sup\|a(u)\|$ from Appendix~\ref{app:E} and take $K=2B+2$. By decreasing $r_0$ uniformly, the two inequalities give
\begin{equation*}
D^+y_s\le-\gamma y_s+C_K r^{3/2-s},\qquad
 y_s^+\le(1-\eta\gamma)y_s+C_K\eta r^{3/2-s}. \tag{P30}\label{P30}
\end{equation*}

First take $s=1$ and require $C_K\sqrt{C_Rr_0}\le\gamma$. Since $y_1(0)\le B$, integration with the exponential factor or induction gives $y_1\le B+1$. Thus $\|h\|/r\le2B+1<K$ at any proposed first exit in flow or at the next iterate. The bound holds for all time. For $s=3/2$ integration or summation of \eqref{P30} now gives
\begin{equation*}
y_{3/2}\le B r_0^{-1/2}e^{-\gamma t}+C_K/\gamma .
\end{equation*}

Multiplying by $r^{3/2}$ and using $r/r_0\le C_R$ proves \eqref{P26}.

\subsection{Controlling the radius and angle}

By \eqref{P27} to \eqref{P29} we have $|\dot r|\le Cr^2$ or $|r^+-r|\le C\eta r^2$. Taking $r_0$ small ensures $r^+\ge r/2$, so $1/r^+-1/r\le2C\eta$. The flow derivative of $1/r$ is bounded above by $C$. Both give
\begin{equation*}
r(t)\ge(r_0^{-1}+C_2t)^{-1}. \tag{P31}\label{P31}
\end{equation*}

Put $E_t=e^{-\gamma t}+\sqrt r$. Equations \eqref{P26} and \eqref{P27} give $\mathcal R=r\xi+O(rE_t)$. From \eqref{P24}, \eqref{P28} and \eqref{P29},
\begin{equation*}
\dot u=-\tfrac r2\nabla_S \mathcal H(u)+O(rE_t),\qquad
 (u^+-u)/\eta=-\tfrac r2\nabla_S \mathcal H(u)+O(rE_t)
\end{equation*}
in the two cases, since $\eta r^2\le C r^{3/2}$. The leading term in the change of $\mathcal H$ per unit time is $-r\|\nabla_S \mathcal H\|^2/2$. The gradient is bounded and the remainder from \eqref{P25} per unit time is $O(\sqrt\eta\,r^{3/2})$. Therefore
\begin{equation*}
\frac{d}{dt}\mathcal H(u(t))\le C rE_t,\qquad \mathcal H(u^+)-\mathcal H(u)\le C\eta rE_t . \tag{P32}\label{P32}
\end{equation*}

Projection of \eqref{P27} by $I-P_J$ removes the entire $Jp$ term even during the initial transient. In particular
\begin{equation*}
\|\mathcal R\|\ge r\sqrt{\mathcal H(u)}-C r^{3/2}. \tag{P33}\label{P33}
\end{equation*}

Whenever $\mathcal H(u)\ge \mathcal H_*/2$, take $r_0$ small enough that $C\sqrt{C_Rr_0}\le\sqrt{h_*/2}/2$ in \eqref{P33}. Then $\mathcal E\ge h_*r^2/16$. The upper rate already proved, with the initial loss above, implies at every such time
\begin{equation*}
r(t)\le C(r_0^{-1}+t)^{-1}. \tag{P34}\label{P34}
\end{equation*}

On any interval where $\mathcal H\ge \mathcal H_*/2$, the total increase between its endpoints is at most $C\sqrt{r_0}$ by \eqref{P32}. Indeed the integral of $r e^{-\gamma t}$ is bounded by $C_Rr_0/\gamma$ using \eqref{P23}, and the integral of $r^{3/2}$ on the interval is at most $C\int_0^\infty(r_0^{-1}+t)^{-3/2}\,dt=2C\sqrt{r_0}$ by \eqref{P34}. For descent the same estimates hold for sums weighted by $\eta$, with additional terms at most $C\eta_0(r_0+r_0^{3/2})$. For each decreasing majorant the left sum on the whole grid is at most its integral plus $\eta$ times its initial value. These estimates are uniform in the terminal time and step.

\subsection{Choosing one initial direction for all times}

Fix any finite horizon $T$, a grid time for descent. The endpoint map $u_0\mapsto u(T)$ on the sphere of $E$ is continuous and homotopic to the identity by following the trajectories. In descent interpolate each update linearly before normalizing the extra row. Its norm stays positive throughout by Appendix~\ref{app:D}. This gives a continuous homotopy also for descent.

We recall why such a sphere map is onto. If it missed a point it would contract to a constant by stereographic projection, so the identity would also contract. Such a contraction would give a continuous map from the closed unit ball to its sphere equal to the identity on the boundary, by following the contraction as the radius decreases from one to zero. To see the impossibility directly, write $j=\dim E\ge2$. Extend this map constantly along rays outside the ball and convolve with a smooth nonnegative kernel of integral one supported in a sufficiently small ball. Uniform continuity near the ball gives a smooth approximation $f$ within $1/4$ of the map on the ball. In a thin boundary collar the original map is within $1/4$ of $x$ by continuity and its boundary values. A smooth radial cutoff there interpolates $f$ to $x$ near the boundary, giving a smooth map $F$ equal to $x$ near the boundary and everywhere within $1/2$ of the original map. It never takes values of norm below $1/2$.

Choose a smooth nonnegative function $q$ of integral one supported in $\|x\|<1/2$ and set $Q(x)=\int_0^{x_1}q(s,x_2,\ldots,x_j)\,ds$. For any smooth map $F$ the exterior derivative of
\begin{equation*}
Q(F)\,dF_2\wedge\cdots\wedge dF_j
\end{equation*}
is $q(F)\det(DF)\,dx_1\wedge\cdots\wedge dx_j$, by the product rule and alternation. Its integral over the ball depends only on the boundary form by integration by parts. For the constructed $F$ this integral is zero, while for the identity it is one, with identical boundary forms. The contradiction proves that the endpoint map is onto.

Choose a preimage of a maximizer, so $\mathcal H(u(T))=\mathcal H_*$. If there were a value below $\mathcal H_*/2$, in flow start the final interval at the last equality with $\mathcal H_*/2$. In descent start at the grid point just after the last value below $\mathcal H_*/2$. The entering step increases $\mathcal H$ by at most $C\eta r_0$ by \eqref{P23} and \eqref{P32}, even if it ends at $T$. On the final interval the increase is at most $C\sqrt{r_0}$ by \eqref{P34} and the preceding estimates. Taking $r_0$ uniformly small makes the combined gain less than $h_*/2$, a contradiction.

For each horizon the initial directions keeping $\mathcal H\ge \mathcal H_*/2$ through that horizon form a nonempty closed set by continuity. These sets are nested as the horizon increases. Compactness of the sphere gives a common direction for an unbounded sequence of horizons, hence for all times. Only the inequality throughout the interval is imposed in this intersection. For this single start $\mathcal E\ge h_* r^2/16$ always. Together with \eqref{P31} this proves the lower bound in \eqref{P6}, and \eqref{P5} gives the upper bound. When $k\ge2$ the distinct lines span at least two dimensions, so $E$ can be the teacher span. For $(1,0)$ the whole path has $y=0$. This proves the claimed slow rates in Theorems~\ref{thm:opt} and~\ref{thm:relu}.

\typeout{==appG==}\section{Exact width and the one-dimensional restriction}\label{app:G}
This appendix proves the following statement, which contains Proposition~\ref{prop:width}.

\begin{proposition}[Exceptional cases]\label{prop:exceptional}
For sufficiently small loss the following hold. At $m=k$ the optimal exponent is $1/2$ and the loss decays exponentially. For $k=1$ this also holds at every width when the rows are confined to the teacher line, in particular in dimension one. For ReLU the displacement $b-b_*$ must lie on that line too. With unrestricted rows in dimension at least two and $m\ge2$ the slow starts of Proposition~\ref{prop:opt-precise} apply even to a single teacher.
\end{proposition}

At $m=k$ each retained group in Appendix~\ref{app:C} has positive mass for sufficiently small loss. There is exactly one active row per group and no other row. For $L$, after signs and permutation, \eqref{P10} gives $\|\mathbf W-V_{\rm rows}\|\le C\delta$ with $V_{\rm rows}=(v_a)_a$. The inverse map $w\mapsto w/\sqrt{\|w\|}$ has derivative
\begin{equation*}
\|w\|^{-1/2}(I-\widehat w\widehat w^T/2),\qquad \widehat w=w/\|w\|,
\end{equation*}
bounded on the balls of radius $A_-/2$ about the teachers. Hence $\|Z-Z_*\|\le C\delta$. With $h_Z=Z-Z_*$, the first component of \eqref{P20} for $(1,0)$ gives
\begin{equation*}
\nabla L=J_0^*J_0 h_Z+O(\|h_Z\|^{3/2}),\qquad \delta\le C\|h_Z\|.
\end{equation*}

The positive lower singular bound in Appendix~\ref{app:E} implies $\|\nabla L\|\ge c_e\sqrt L$ for small loss. This inequality is invariant under the signs and permutation used to prove it.

For one teacher and rows on its line, $g=(S-A_1)\phi_{e_1}$. Thus $\delta=|S-A_1|$, $G=\sqrt S\,\delta$ and $\nabla L=2(S-A_1)Z$ by \eqref{P2}. The line is invariant, and $S$ is bounded above and away from zero at small loss. This gives the same exponent at every width on the line.

For absolute values with a linear term the squared gradient adds $\|y\|^2$ and the dynamics in $Z$ are unchanged. More generally the estimates preceding \eqref{P14} transfer $\|\nabla L\|\ge c_e\sqrt L$ to $\|\nabla\mathcal E\|\ge c_e'\sqrt{\mathcal E}$ wherever the former holds. Thus the exact-width conclusion applies also to ReLU, as does the one-teacher conclusion in dimension one. In higher dimensions for ReLU the line is invariant when the rows and $y$ all start on it, by reflection.

Taking a common $0<c_e\le1$ on a sufficiently small sublevel within $\mathcal E\le\varepsilon_0$, the differential identity for the loss and \eqref{P19} give respective decay factors $e^{-c_e^2t}$ and $(1-\eta c_e^2/2)^n$. The latter base is positive throughout $0<\eta\le\eta_0$. On the bounded sublevel \eqref{P2} and \eqref{P4} give $\|\nabla\mathcal E\|\le C\sqrt{\mathcal E}$. Rescaling the teacher rows of the padded fit slightly while fixing $b=b_*$ gives arbitrarily small positive losses in each case. This excludes every exponent below $1/2$ and completes the proofs.

\typeout{==appH==}\section{Proof of Theorem~\ref{thm:thr}}\label{app:H}
Let $X$ have the standard Gaussian law on $\mathbb R^d$. Let $1\le k\le d$ and let $e_1,\ldots,e_k$ be orthonormal. Fix $\kappa\ge1$ and weights $\kappa^{-1}\le\omega_a\le\kappa$. Write $\omega=(\omega_a)_{a=1}^k$ and $A_*=\sum_a\omega_a$. For a finite family of rows $z_i\in\mathbb R^d$ consider either of the following pairs of student and teacher functions, evaluated at $X$. Here $t_+=\max(t,0)$ and $|\cdot|$ denotes Euclidean length or absolute value.
\begin{center}
\begin{tabular}{l|c|c}
 &$f$&$f_*$\\ \hline
absolute value&$\sum_i |z_i|\,|z_i^TX|$&$\sum_a\omega_a |e_a^TX|$\\
ReLU&$b^TX+\sum_i |z_i|(z_i^TX)_+$&$b_*^TX+\sum_a\omega_a(e_a^TX)_+$
\end{tabular}
\end{center}
In the second model $b_*\in\mathbb R^d$ is arbitrary and $b\in\mathbb R^d$ is trained. Let $\theta$ denote all student parameters and set
\[
 \mathcal L=\tfrac12\mathbb E[(f-f_*)^2],\qquad \dot\theta=-\nabla\mathcal L(\theta)
\]
with the Euclidean gradient.

\begin{restated}[Theorem~\ref{thm:thr}, in the form proved]
There are constants $c,c',C>0$ depending only on $\kappa$ such that whenever $\mathcal L\le c$,
\[
 \|\nabla\mathcal L\|\ge c' k^{-\alpha}\mathcal L^{3/4},\qquad
 \alpha=\begin{cases}1/4&\text{absolute value},\\3/4&\text{ReLU}.\end{cases}
\]
From every initial parameter the flow has a unique solution for all forward times. If $\mathcal L(t_0)\le c$, the remaining path has finite length and the parameters converge to an exact fit. For $t\ge t_0$,
\[
 \mathcal L(t)\le\left[\mathcal L(t_0)^{-1/2}+\tfrac12(c')^2 k^{-2\alpha}(t-t_0)\right]^{-2},
\]
where the right side is zero if $\mathcal L(t_0)=0$. Within $Ck^{113/2}$ additional time the loss is at most $2^{-584}k^{-110}$. For $\kappa=1$ the weights are all one and the constants are absolute.
\end{restated}

For $t_0=0$ the decay bound gives $\mathcal L(t)\le 4(c')^{-4}k^{4\alpha}/t^2$, that is $\mathcal L(t)\le C k/t^2$ for absolute values and $\mathcal L(t)\le Ck^3/t^2$ for ReLU, which is the form stated in Theorem~\ref{thm:thr}. The case $\kappa=1$ is the case of orthonormal teacher rows of unit length.

\subsection{Notation}
Write $\|\cdot\|_2$ for the Gaussian $L^2$ norm and also for the Euclidean norm of a finite family, with squared lengths summed for vector entries. Write $\|\cdot\|_F$ for the Frobenius norm and $\|\cdot\|_{\rm op}$ for the Euclidean operator norm. The letter $C$ denotes positive upper bounds which may increase from line to line and depend only on $\kappa$.

For a random variable $Y$ write $\bar Y=Y-\mathbb EY$. Put
\begin{equation*}
\phi(x)=|x^TX|,\qquad \mu=\mathbb E|e_1^TX|=\sqrt{2/\pi},\qquad
 F(x)=\overline{\phi(x)}=\phi(x)-\mu|x|.
\end{equation*}

Define
\begin{equation*}
\begin{aligned}
 w_i&=|z_i|z_i,\qquad r_i=|z_i|^2=|w_i|,\qquad S=\sum_i r_i,\\
 G&=\sum_i\phi(w_i),\qquad G_*=\sum_a\omega_a\phi(e_a),\\
 g&=G-G_*,\qquad \delta=\|g\|_2,\qquad L=\delta^2/2 .
\end{aligned}
\end{equation*}

On nonzero rows $u_i=z_i/|z_i|$ and $w_i=r_i u_i$. For $x\ne0$ the derivative into $L^2$ is
\begin{equation*}
D\phi(x)y=\operatorname{sign}(x^TX)y^TX .
\end{equation*}

Indeed, the linearization error divided by the increment length tends to zero whenever $x^TX\ne0$ and is bounded by $2|X|$. Dominated convergence applies to its square. The derivative is unchanged by positive dilation of $x$. At $z_i=0$ the map $z_i\mapsto\phi(w_i)$ has zero derivative since $\|\phi(w_i)\|_2=r_i$. The same holds for $z_i\mapsto w_i$. Omit zero rows in sums involving directions.

We first treat the even loss $L$. Reversing any subset of rows preserves $G$ and acts orthogonally on the parameters. For $0<\delta\le c_0$, where $c_0$ will depend only on $\kappa$, we shall construct a row direction $\Xi$ such that
\begin{equation*}
\|g-DG[\Xi]\|_2\le 0.8\delta,\qquad
 \|\Xi\|^2\le C\sqrt k\,\delta .                                      \tag{T1}\label{T1}
\end{equation*}

Here $DG$ differentiates in the parameters $z_i$. Then $\langle\nabla L,\Xi\rangle=\langle g,DG[\Xi]\rangle\ge 0.2\delta^2$, so $\|\nabla L\|\ge 0.2 C^{-1/2} k^{-1/4}\delta^{3/2}$.

We shall approximate $G_*$ by a function $H$ in the range of $DG$. Low moments control the mass and directions in caps about the teacher lines. Tests at a common scale inside these caps control the error near the hyperplanes $e_a^TX=0$. We estimate the centred error first and match the mean separately. Finally we realize $G-H$ as $DG[\Xi]$ with the length bound in \eqref{T1}.

\subsection{Kernel and moments}

For nonzero $x,y$ let $\widehat x=x/|x|$, $\widehat y=y/|y|$ and $q=\widehat x\cdot\widehat y$. Then
\begin{equation*}
K(x,y)=\langle F(x),F(y)\rangle
 =\mu^2|x||y|J(q),\qquad J(q)=\sqrt{1-q^2}+q\arcsin q-1 .
\end{equation*}

Indeed, for unit vectors at angle $\psi\in(0,\pi)$, the planar Gaussian has mean squared radius two and independent uniform angle. On $[-\pi/2,\pi/2]$ the second cosine in $\cos t\cos(t-\psi)$ changes sign at $\psi-\pi/2$. Integrating $(\cos\psi+\cos(2t-\psi))/2$ with this sign and doubling gives
\begin{equation*}
\int_0^{2\pi}|\cos t\cos(t-\psi)|\,dt
 =2\big(\sin\psi+(\pi/2-\psi)\cos\psi\big).
\end{equation*}

Multiplying by $2/(2\pi)$ and subtracting $\mu^2$ gives the formula. For collinear unit vectors the uncentred product has expectation one, giving the same result.

Since $J(0)=J'(0)=0$, $J'=\arcsin$ and $J''(q)=(1-q^2)^{-1/2}$ in the interior, integration of the binomial series gives
\begin{equation*}
J(q)=\sum_{m\ge1} a_{2m}q^{2m},\qquad
 a_{2m}=\frac{\binom{2m-2}{m-1}}{4^{m-1}(2m-1)(2m)},\qquad
 a_2=\tfrac12,\quad a_4=\tfrac1{24}.
\end{equation*}

By monotone convergence $\sum_m a_{2m}=J(1)=\pi/2-1$. Thus the series holds also at both endpoints and $0\le J(q)\le J(1)q^2$.

For fixed unit $y$ the Hessian of $K(\cdot,y)$ is uniformly Lipschitz in operator norm on $1/2\le |x|\le2$. To see this, put $u=\widehat x$, $v=y-qu$ and $P=I-uu^T$. Since $Du=P/|x|$ and $\nabla q=v/|x|$, differentiation gives
\begin{equation*}
\mu^{-2}\nabla_x K=uJ(q)+v\arcsin q,\qquad
 \mu^{-2}\nabla_x^2 K=|x|^{-1}\left[(|v|-1)P+\frac{vv^T}{|v|}\right].
\end{equation*}

Here $J-qJ'=|v|-1$. The last quotient extends by zero at $v=0$. Its derivative off zero in direction $z$ has operator norm at most $6|z|$, by the product rule. Integration on segments, splitting at zero if necessary, proves Lipschitz continuity. All other factors are bounded and Lipschitz on the annulus. The gradient extends continuously to the poles by the first formula and differentiability of $\phi$ away from zero. Integrating the Hessian formula for the gradient on short segments across a pole gives the same derivative there by continuity. On a segment of the annulus lying on the polar line the gradient is constant and the displayed Hessian annihilates the radial direction. On unit pairs the gradient is jointly Lipschitz since $\arcsin q$ equals $\pi/2$ minus spherical distance, and spherical distance is at most $\pi/2$ times chord length.

Write
\begin{equation*}
\mathfrak E_j=\sum_i r_i u_i^{\otimes j}-\sum_a\omega_a e_a^{\otimes j}.
\end{equation*}

The identity $\langle u^{\otimes j},v^{\otimes j}\rangle=(u\cdot v)^j$ and absolute convergence give
\begin{equation*}
\delta^2=\mu^2\left((S-A_*)^2+\sum_{m\ge1}a_{2m}\|\mathfrak E_{2m}\|_F^2\right).
\end{equation*}

In particular $|S-A_*|\le\delta/\mu$, $\|\mathfrak E_2\|_F\le\sqrt2\,\delta/\mu$ and $\|\mathfrak E_4\|_F\le\sqrt{24}\,\delta/\mu$. With $u_{ia}=u_i\cdot e_a$ put
\begin{equation*}
D_a=\sum_i r_i u_{ia}^2(1-u_{ia}^2)
 =\langle\mathfrak E_2,e_a^{\otimes2}\rangle-\langle\mathfrak E_4,e_a^{\otimes4}\rangle .
\end{equation*}

The diagonal tensors are orthonormal at each order, so $\|D\|_2\le C\delta$.

Set $h_0=1/16$ and $I_a=\{i:u_{ia}^2\ge(1+h_0^2)^{-1}\}$. These caps about the lines are disjoint since $(1+h_0^2)^{-1}>1/2$. Denote their complement by $I_*$. Orient each row in $I_a$ towards $e_a$ and write
\begin{equation*}
u_i=c_i(e_a+v_i),\quad v_i\perp e_a,\quad s_i=|v_i|\le h_0,\quad
 c_i=(1+s_i^2)^{-1/2},\qquad p_i=r_i c_i .
\end{equation*}

Define
\begin{equation*}
(P_a,Z_a,E_a)=\sum_{i\in I_a}p_i(1,v_i,s_i^2),\quad
 V=\sum_a\sum_{i\in I_a}p_i v_i v_i^T,\quad V_*=\sum_{i\in I_*}r_i u_i u_i^T .
\end{equation*}

We claim that
\begin{equation*}
\|P-\omega\|_2+\|Z\|_2+\|E\|_2+\|V\|_F+\|V_*\|_F\le C\delta .       \tag{T2}\label{T2}
\end{equation*}

Outside $I_a$, $1-u_{ia}^2\ge1/257$. Inside, $u_{ia}^2(1-u_{ia}^2)=s_i^2/(1+s_i^2)^2$. Hence
\begin{equation*}
\sum_{i\notin I_a}r_i u_{ia}^2+\sum_{i\in I_a}r_i s_i^2\le257D_a .
\end{equation*}

This bounds $E_a$ and, since $|c_i^j-c_i|\le Cs_i^2$ for $j=2,4$, bounds the difference between $P_a-\omega_a$ and $e_a^T\mathfrak E_2 e_a$ by $CD_a$.

Contract $\mathfrak E_4$ with $e_a$ in three slots and project the last slot onto $e_a^\perp$. The teacher gives zero. The rows outside $I_a$ contribute at most $\sum_{i\notin I_a}r_i|u_{ia}|^3\le257D_a$ in norm. The inside contribution $\sum_{i\in I_a}r_i c_i^4 v_i$ differs from $Z_a$ by at most $CD_a$. The projected slices have sum of squared lengths at most $\|\mathfrak E_4\|_F^2$ by orthogonality in the first three slots. This proves the bound for $Z$.

Put $\beta_a=\sum_{i\in I_a}r_i c_i^2-\omega_a$ and $\xi_a=\sum_{i\in I_a}r_i c_i^2 v_i$. The same coefficient comparison gives $\|\beta\|_2+\|\xi\|_2\le C\delta$. Now
\begin{equation*}
\mathfrak E_2=\sum_a(\beta_a e_a e_a^T+e_a\xi_a^T+\xi_a e_a^T)
       +V_*+\sum_a\sum_{i\in I_a}r_i c_i^2 v_i v_i^T .
\end{equation*}

The three sums in parentheses have Frobenius norms $\|\beta\|_2,\|\xi\|_2,\|\xi\|_2$ separately. The remaining matrix thus has Frobenius norm at most $C\delta$ and dominates both $V_*$ and $V/2$ in positive semidefinite order, since $c_i\ge1/2$. This proves \eqref{T2}, using
\begin{equation*}
0\preceq B\preceq A\quad\Longrightarrow\quad
 \|B\|_F^2\le\operatorname{tr}(AB)\le\|A\|_F\|B\|_F
\end{equation*}
by nonnegativity of $\operatorname{tr}(B^{1/2}(A-B)B^{1/2})$.

\subsection{A common scale}

For $t=h_0 2^{-l}$, $l=0,1,\ldots$, let $m_a(t)$ be the sum of $p_i$ in $I_a$ with $t/2<s_i\le t$. We first prove
\begin{equation*}
\sum_{a,t} t^3m_a(t)^2\le C\delta^2 .                                 \tag{T3}\label{T3}
\end{equation*}

Write $\varphi$ for the standard normal density and set $\chi(y)=16(y-1)^2(2-y)^2$ on $[1,2]$, zero elsewhere. With $x=e_a^TX$ use the tests
\begin{equation*}
\psi_{a,t}=t^{-2}\chi''(x/t)/\varphi(x),\qquad
 \|\psi_{a,t}\|_2^2=t^{-3}\int_1^2\frac{\chi''(y)^2}{\varphi(ty)}\,dy\le Ct^{-3}.
\end{equation*}

The second derivative is taken almost everywhere. Each test has mean zero since $\chi'$ vanishes at both endpoints. The tests are orthogonal by disjoint interiors for one coordinate and by independence for distinct coordinates.

Condition on $Y=X-xe_a$. Each teacher summand is affine in $x$ on $[t,2t]$, and hence pairs to zero. Integration by parts twice, splitting at the corner of the absolute value and using the vanishing endpoint values of $\chi,\chi'$, gives, for $u_{ia}\ne0$,
\begin{equation*}
\langle r_i\phi(u_i),\psi_{a,t}\rangle
 =2r_i|u_{ia}|\,\mathbb E\chi\left(-\frac{u_i^TY}{tu_{ia}}\right).
\end{equation*}

For $u_{ia}=0$ the pairing is zero. All contributions are nonnegative. On the indicated shell the argument is normal with standard deviation $s_i/t\in(1/2,1]$. On $[5/4,7/4]$ its density is at least $\varphi(7/2)$ and $\chi\ge9/16$. Thus $\langle g,\psi_{a,t}\rangle\ge c_1 m_a(t)$ for an absolute $c_1>0$. Summing the squared pairings with the normalized tests gives \eqref{T3} by Bessel's inequality.

Let $0<\varepsilon<1/4$. For a scale $h$ in the same sequence with $h\le\min(\varepsilon,1/32)$ define
\begin{equation*}
N_a=\{i\in I_a:s_i\le h\},\qquad
 (R_a,M_a,\mathcal A_a)=\sum_{i\in N_a}p_i(1,v_i,s_i^2),\qquad B_a=P_a-R_a .
\end{equation*}

For sufficiently small $\delta$ we can select one such $h$ for all axes with
\begin{equation*}
\frac{\|\mathcal A\|_2}{\sqrt h}+\sqrt h\,\|M\|_2+h^{3/2}\|B\|_2\le\varepsilon\delta,
 \qquad \max_a|R_a-\omega_a|\le\varepsilon/\kappa .                         \tag{T4}\label{T4}
\end{equation*}

Indeed, write $d_a(t)=t^{3/2}m_a(t)$. The shell bounds and $M_a=Z_a-\sum_{i\in I_a\setminus N_a}p_i v_i$ give
\begin{equation*}
\begin{aligned}
 \mathcal A_a/\sqrt h&\le\sum_{t\le h}(t/h)^{1/2}d_a(t),\\
 \sqrt h\,|M_a|&\le\sqrt h\,|Z_a|+\sum_{t>h}(h/t)^{1/2}d_a(t),\\
 h^{3/2} B_a&=\sum_{t>h}(h/t)^{3/2}d_a(t).
\end{aligned}
\end{equation*}

Among $R_a,M_a,\mathcal A_a,B_a$, zero slopes contribute only to $R_a$. In the joint $\ell^2(a,h)$ norm, each shift of the scale sequence extended by zero has norm at most $\|d\|_2$. The weights of these shifts are geometric with ratios $2^{-1/2}$ or $2^{-3/2}$, and $\sum_h h\le2h_0$. By the triangle inequality, \eqref{T2} and \eqref{T3}, the sum over $h$ of the squares of the left side of the first inequality in \eqref{T4} is at most $C_1\delta^2$, with $C_1$ independent of $\varepsilon$. Among the first $N>C_1/\varepsilon^2$ eligible scales at least one therefore satisfies the first inequality.

Let $h_{\min}$ be the last of these $N$ scales. For the selected scale, \eqref{T2} implies
\begin{equation*}
\|R-\omega\|_2\le(C_2+\varepsilon h_{\min}^{-3/2})\delta .
\end{equation*}

It suffices to impose $(C_2+\varepsilon h_{\min}^{-3/2})c_0\le\varepsilon/\kappa$ and $0<c_0\le h_{\min}^2$. Then $\delta\le h$ and
\begin{equation*}
(1-\varepsilon)\omega_a\le R_a\le(1+\varepsilon)\omega_a,\qquad
 1/R_a\le2\kappa,\qquad \omega_a/R_a\le(1-\varepsilon)^{-1}.
\end{equation*}

We shall fix $\varepsilon$ after deriving estimates uniform in these scales.

\subsection{Two tests on a cap}

For $v\perp e_a$, $0<s=|v|\le h$, set
\begin{equation*}
\begin{aligned}
 q_a(v)&=\phi(e_a+v)-\phi(e_a)-D\phi(e_a)v,\\
 \mathfrak w_a(v)&=q_a(v)-\tfrac12Dq_a(v)v,\\
 b_a(v)&=q_a(v)-(s/h)^2q_a(hv/s).
\end{aligned}
\end{equation*}

Set all three to zero at $v=0$. Let $Q_a,W_a,T_a$ be the respective sums with weights $p_i$ at $v_i$ for $i\in N_a$, and put $U^2=\sum_a\|Q_a\|_2^2$. We claim
\begin{equation*}
\|W_a\|_2\le 0.51\|Q_a\|_2,\qquad
 \|\bar T_a-Q_a\|_2\le C \mathcal A_a/\sqrt h .                                  \tag{T5}\label{T5}
\end{equation*}

Condition on $Y=X-(e_a^TX)e_a$ and write $\ell=|v^TY|$, $x=|e_a^TX|$. When $e_a^TX$ has sign opposite to $v^TY$ and $0<x<\ell$, the sign change gives $q_a(v)=2(\ell-x)$ and $Dq_a(v)v=2\ell$, so $\mathfrak w_a(v)=\ell-2x$. Elsewhere both tests $q_a(v),\mathfrak w_a(v)$ vanish almost surely.

For two intervals on the same side of zero with $\ell\le\ell'$, the unweighted product integrals are
\begin{equation*}
\begin{aligned}
 I_w&=\int_0^\ell(\ell-2x)(\ell'-2x)\,dx=\ell^3/3,\\
 I_q&=4\int_0^\ell(\ell-x)(\ell'-x)\,dx=2\ell^2\ell'-2\ell^3/3 .
\end{aligned}
\end{equation*}

Thus $I_w\le I_q/4$. Also $\int_0^\ell |(\ell-2x)(\ell'-2x)|\,dx\le\ell^2\ell'\le I_q$. Opposite sides give zero product.

For nonzero slopes project $Y$ onto their span, of dimension $n=1$ or $2$. At fixed direction $\varsigma$ in this span write the projection as $R\varsigma$ and set $x=Ry$. The two lengths scale with $R$ and their order and sides are fixed. The product and differential contribute $R^3$. Integration of the radial factor gives
\begin{equation*}
\frac{\int_0^\infty R^{n+2}\exp(-(1+y^2)R^2/2)\,dR}
      {\int_0^\infty R^{n+2}\exp(-R^2/2)\,dR}
 =(1+y^2)^{-(n+3)/2}.
\end{equation*}

Thus the product integrals for the lengths at radius one acquire this weight, up to a common positive factor. On the overlap $0\le y\le h$ the weight lies between $1-\upsilon$ and $1$, with $\upsilon=5h^2/2$, by convexity. The signed integral for $\mathfrak w$ is at most $I_w+\upsilon I_q$ by the absolute product bound, and the integral for $q$ is at least $(1-\upsilon)I_q$. Since $h\le1/32$,
\begin{equation*}
\frac{1/4+\upsilon}{1-\upsilon}\le\frac{512+5}{2048-5}
 =\frac{517}{2043}<0.253060<0.2601=0.51^2 .
\end{equation*}

Integrating over directions and summing over pairs with positive weights proves the first inequality in \eqref{T5}.

The bounded coordinate density gives $\|q_a(v)\|_2^2\le C\mathbb E\ell^3\le Cs^3$ and $\mathbb E q_a(v)\le Cs^2$. In particular $\|T_a-Q_a\|_2\le C\sum_{i\in N_a}p_i(s_i/h)^2h^{3/2}=C\mathcal A_a/\sqrt h$. Since centring is a contraction and $\mathbb E Q_a\le C\mathcal A_a$, this proves the second inequality in \eqref{T5}.

For $y\perp e_a$ we also have
\begin{equation*}
\|Dq_a(v)y\|_2^2\le C\mathbb E[\ell(y^TY)^2]\le Cs|y|^2,\qquad
 |\langle\bar b_a(v),D\phi(e_a)y\rangle|\le Cs^2|y|.
\end{equation*}

The derivative difference is bounded by $2|y^TY|$ on the sign change interval and vanishes elsewhere. Also $D\phi(e_a)y$ has mean zero. The area of the triangle for $q_a(v)$ is $\ell^2$, giving a pairing bounded by $C\mathbb E[\ell^2|y^TY|]\le Cs^2|y|$. The rescaled triangle satisfies the same bound. These expectation bounds follow from Cauchy-Schwarz and $\mathbb E(y^TY)^4=3|y|^4$.

\subsection{Pairings on different lines}

Fix a centred test $\bar b_a(v)$ or $\overline{\mathfrak w_a(v)}$ with $v=sn$, $s>0$, $|n|=1$. Let $\Pi$ project onto $\operatorname{span}(e_a,n)$. Its pairing $f_a(y)$ with $\phi(y)$ is obtained by applying one of the following functionals to $f(t)=K(e_a+tn,y)$.
\begin{equation*}
\begin{aligned}
 \mathcal B_s f&=f(s)-f(0)-sf'(0)-(s/h)^2[f(h)-f(0)-hf'(0)],\\
 \mathcal W_s f&=f(s)-f(0)-s(f'(s)+f'(0))/2 .
\end{aligned}
\end{equation*}

Here $\mathcal B_s$ corresponds to $b_a(v)$ and $\mathcal W_s$ to $\mathfrak w_a(v)$. Both annihilate polynomials of degree at most two. If $f''$ has Lipschitz constant $M$ on $[0,h]$, subtraction of the quadratic Taylor polynomial at zero leaves value and derivative bounded by $Mt^3/6$ and $Mt^2/2$ at $t$. Thus
\begin{equation*}
|\mathcal B_s f|\le M(s^3+s^2h)/6,\qquad
 |\mathcal W_s f|\le M s^3(1/6+1/4).
\end{equation*}

The kernel Hessian bound and homogeneity in $y$ give $|f_a(y)|\le Chs^2|y|$ even at collinearity.

Whenever $1/2\le |y|\le2$ and the correlations for $0\le t\le h$ stay a fixed absolute distance from $\pm1$, directional derivatives in $y$ satisfy
\begin{equation*}
\begin{aligned}
 |f_a(y)|&\le Chs^2|\Pi y|^2,\\
 |\partial_z f_a(y)|&\le Chs^2(|\Pi y|\,|\Pi z|+|\Pi y|^2|z|),\\
 |\partial_z^2 f_a(y)|&\le Chs^2(|\Pi z|^2+|\Pi y|^2|z|^2).
\end{aligned}                                                             \tag{T6}\label{T6}
\end{equation*}

Indeed $J(q)=q^2 j(q)$ with $j$ smooth on the compact correlation interval. Write $K(x,y)=\mu^2(x\cdot y)^2 j(q)/(|x||y|)$, $x=e_a+tn$. After three $t$ derivatives each surviving numerator factor from $(x\cdot y)^2$ is either $x\cdot y$ or $n\cdot y$, bounded by $2|\Pi y|$. Each $y$ derivative may replace one by a factor bounded by $2|\Pi z|$. Derivatives of the remaining smooth factor are bounded for unit increments by the chain rule for norms and inner products, uniformly in dimension. Apply the functional bounds with the supremum of the third $t$ derivative and use $2ab\le a^2+b^2$ for the mixed product in the last estimate.

For two centred tests at distinct axes $a,b$ with slopes $sn,tm$ the pairing is bounded in modulus by
\begin{equation*}
Ch^2s^2t^2\big((n\cdot e_b)^2+(m\cdot e_a)^2+(n\cdot m)^2\big).
\end{equation*}

Indeed the correlations are at most $2h+h^2$ in modulus. Apply the functional bounds successively to $K(e_a+\xi n,e_b+\xi' m)$, using its derivative of order three in each variable. The two numerator factors are copies of
\begin{equation*}
\xi(n\cdot e_b)+\xi'(m\cdot e_a)+\xi\xi'(n\cdot m).
\end{equation*}

Each copy and all its derivatives on $[0,h]^2$ are bounded by the sum of the three absolute inner products. Squaring this bound gives the claim.

Write $\sum_{a,i\in N_a}$ for $\sum_a\sum_{i\in N_a}$. Define
\begin{equation*}
V_N=\sum_{a,i\in N_a}p_i v_i v_i^T,\quad
 D_{\mathcal A}=\sum_a \mathcal A_a e_a e_a^T,\quad H_0=D_{\mathcal A}+V_N=\sum_{a,i\in N_a}p_i s_i^2\Pi_i ,
\end{equation*}
where $\Pi_i$ projects onto $\operatorname{span}(e_a,v_i)$ for $s_i>0$ and zero slopes are omitted from the projection sum. By \eqref{T2}, $V_N\preceq V$ and $\mathcal A_a\le E_a$ give $\|H_0\|_F\le C\delta$. Summing the cross bound with weights $p_i p_j$ and extending the nonnegative sums to all pairs gives at most
\begin{equation*}
Ch^2\big(2\operatorname{tr}(V_N D_{\mathcal A})+\operatorname{tr}(V_N^2)\big)
 \le Ch^2\delta^2 .
\end{equation*}

For example the first trace sums $p_i(v_i\cdot e_b)^2 \mathcal A_b$ over near rows $i$ and all $b$. The bound also holds with extra factors $\omega_a/R_a,\omega_b/R_b$ by \eqref{T4}. The diagonal blocks for $\bar T_a$ have joint norm at most $U+C\|\mathcal A\|_2/\sqrt h$ by \eqref{T5}. For $\bar W_a$ use contraction under centring and \eqref{T5}. Taking square roots gives
\begin{equation*}
\begin{aligned}
 \left\|\sum_a\bar T_a\right\|_2&\le U+C(\varepsilon+h)\delta,\\
 \left\|\sum_a\omega_a\bar W_a/R_a\right\|_2&\le 0.51 U/(1-\varepsilon)+Ch\delta .
\end{aligned}                                                             \tag{T7}\label{T7}
\end{equation*}

We next prove
\begin{equation*}
\left|\sum_a\left\langle\bar T_a,\,
 g-\sum_{i\in I_a}p_i\phi(e_a+v_i)+\omega_a\phi(e_a)\right\rangle\right|
 \le Ch\delta^2 .                                                         \tag{T8}\label{T8}
\end{equation*}

The rows in $I_*$ have angular separation at least $\arctan h_0-\arctan(h_0/2)>0$ from both signs of each test direction $\widehat{e_a+tn}$, $0\le t\le h$. By \eqref{T6} their total contribution is at most $Ch\operatorname{tr}(H_0 V_*)\le Ch\delta^2$ in modulus.

For each near test $i\in N_a$ with $s_i>0$ use $f_a$ for its pairing, and consider a cap $b\ne a$. Expand $f_a(e_b+v_j)$ at $e_b$ through degree one. The correlations along the segments are bounded by $h+h_0+hh_0$. After summing on $I_b$ and subtracting the teacher, the constant and linear terms are
\begin{equation*}
(P_b-\omega_b) f_a(e_b)+\partial_{Z_b} f_a(e_b).
\end{equation*}

Put $d_b=e_b^TH_0 e_b$. The total constant term is bounded by $Ch\sum_b d_b|P_b-\omega_b|$. For each remainder, \eqref{T6} and $|\Pi_i(e_b+\xi v_j)|^2\le2|\Pi_i e_b|^2+2|\Pi_i v_j|^2$ for $0\le\xi\le1$ give the bound
\begin{equation*}
Chs_i^2\left(|\Pi_i v_j|^2+|\Pi_i e_b|^2 s_j^2\right),
\end{equation*}
since $s_j\le1$. Summation with weights $p_i p_j$ gives at most
\begin{equation*}
Ch\left(\operatorname{tr}(H_0 V)+\sum_b d_b E_b\right).
\end{equation*}

Both estimates are at most $Ch\delta^2$ by \eqref{T2} and $\|d\|_2\le\|H_0\|_F$.

For the linear term split $J(q)=q^2/2+q^4 j_4(q)$, with $j_4$ smooth away from the endpoints. In the second term at least three factors from $(x\cdot y)^4$ retain a projection of $e_b$ after one $y$ derivative and three $t$ derivatives. Since $|\Pi_i e_b|\le1$, its contribution per test is at most $Chs_i^2|\Pi_i e_b|^2|Z_b|$. The total is at most $Ch\sum_b d_b|Z_b|\le Ch\delta^2$.

For the quadratic term the test yields $y^T \mathcal H_i y/|y|$, where
\begin{equation*}
\mathcal H_i=\mathcal B_{s_i}\left[t\mapsto\frac{\mu^2 xx^T}{2|x|}\right],
 \qquad x=e_a+tn,\qquad n=v_i/s_i .
\end{equation*}

Set $\mathcal H_i=0$ at zero slope. We have $\mathcal H_i=\Pi_i \mathcal H_i\Pi_i$ for nonzero slopes and $\|\mathcal H_i\|_{\rm op}\le Chs_i^2$ by applying the functional bound to unit quadratic forms. The positive and negative spectral parts $\mathcal H_i^\pm$ are each dominated by $Chs_i^2\Pi_i$. Thus
\begin{equation*}
0\preceq\sum_{a,i\in N_a}p_i \mathcal H_i^\pm\preceq ChH_0,\qquad
 \left\|\mathcal H\right\|_F\le Ch\|H_0\|_F,\qquad
 \mathcal H=\sum_{a,i\in N_a}p_i \mathcal H_i .
\end{equation*}

Here the Frobenius bound follows by applying positive semidefinite monotonicity separately to the two sums. Since $Z_b\perp e_b$, the derivative of $1/|y|$ vanishes at $e_b$ in direction $Z_b$. Including all pairs in the quadratic term therefore gives
\begin{equation*}
\left|2\sum_b Z_b^T\mathcal H e_b\right|
 \le 2\|Z\|_2\left(\sum_b|\mathcal H e_b|^2\right)^{1/2}
 \le 2\|Z\|_2\|\mathcal H\|_F .
\end{equation*}

Removing the terms with $a=b$ changes the sum by at most $Ch\sum_b \mathcal A_b|Z_b|$. Both bounds are at most $Ch\delta^2$, proving \eqref{T8}.

\subsection{Control of the triangles by the residual}

On its own cap the near sum minus teacher equals
\begin{equation*}
Q_a+(R_a-\omega_a)\phi(e_a)+D\phi(e_a)M_a .
\end{equation*}

In the pairing with $\bar T_a$, the other rows in $I_a$ and the last two explicit terms contribute in total at most
\begin{equation*}
C\sum_a\left[h \mathcal A_a(B_a+|R_a-\omega_a|)+\mathcal A_a|M_a|\right]
 \le C(h+\varepsilon^2)\delta^2 .
\end{equation*}

Indeed use $|f_a(y)|\le Chs_i^2|y|$ and the derivative pairing after \eqref{T5}. Then $|R_a-\omega_a|\le |P_a-\omega_a|+B_a$, and $h\|\mathcal A\|_2\|P-\omega\|_2\le Ch\delta^2$ by \eqref{T2}. The remaining products pair $\|\mathcal A\|_2/\sqrt h$ with $h^{3/2}\|B\|_2$ and $\sqrt h\|M\|_2$ in \eqref{T4}. Replacing $\bar T_a$ by $Q_a$ against $Q_a$ changes the sum by at most $C\varepsilon\delta U$ by \eqref{T5}. Combining \eqref{T7}, \eqref{T8} and Cauchy-Schwarz yields
\begin{equation*}
U^2\le\left\|\sum_a\bar T_a\right\|_2\delta+C\varepsilon\delta U+C(h+\varepsilon^2)\delta^2
 \le (1+C\varepsilon)\delta U+C\varepsilon\delta^2 .
\end{equation*}

If $U>\delta$ divide by $U$. In all cases $U\le(1+C\varepsilon)\delta$.

\subsection{Centred derivatives}

Let $a(i)$ denote the axis of a near row and set $\lambda_i=p_i/R_a$ on $N_a$, so $\sum_{i\in N_a}\lambda_i=1$. The derivative $DF(x)y$ is the centred $D\phi(x)y$ since centring is a bounded linear map. Mixed derivatives in the two arguments of $K$ are therefore inner products of the corresponding derivatives of $F$. For $y_a\perp e_a$ we claim
\begin{equation*}
\left\|\sum_{a,i\in N_a}\lambda_i
 [DF(e_a+v_i)-DF(e_a)]y_a\right\|_2^2
 \le C(h+\delta)\sum_a|y_a|^2 .                                           \tag{T9}\label{T9}
\end{equation*}

Put $Y_0^2=\sum_a|y_a|^2$. Within each axis the squared norm of the average is bounded by the average of squared norms. Centring is a contraction and the estimate for $Dq_a$ after \eqref{T5} gives a total at most $Ch Y_0^2$ for these blocks.

For the other pairs use $DF(e_a+v_i)=DF(u_i)$ by homogeneity. Form matrices $\mathsf B,\mathsf B^0$ of columns $\sqrt{\lambda_i}u_i,\sqrt{\lambda_i}e_{a(i)}$ over the near rows. Then
\begin{equation*}
\mathsf B^0(\mathsf B^0)^T=\sum_a e_a e_a^T,\qquad
 (\mathsf B-\mathsf B^0)(\mathsf B-\mathsf B^0)^T\preceq 4\kappa(D_{\mathcal A}+V_N).
\end{equation*}

Indeed $u_i-e_a=(c_i-1)e_a+c_i v_i$, $(1-c_i)^2\le s_i^2$ and $\lambda_i\le2\kappa p_i$. Apply $(r+s)^2\le2r^2+2s^2$ in each quadratic form. Hence
\begin{equation*}
\|\mathsf B^0\|_{\rm op}=1,\qquad
 \|\mathsf B-\mathsf B^0\|_{\rm op}^2\le4\kappa\|H_0\|_F\le C\delta,\qquad
 \|\mathsf B\|_{\rm op}\le C .
\end{equation*}

Choose independently on either side one of the lists $(u_i)$ and $(e_{a(i)})$, denoting the choices by $(\xi_i)$ and $(\xi'_j)$. Write $q_{ij}=\xi_i\cdot\xi'_j$. Uniformly in $i$,
\begin{equation*}
\sum_{j:a(j)\ne a(i)}\lambda_j q_{ij}^2
 \le 2\sum_{b\ne a(i)}(\xi_i\cdot e_b)^2+2\|(\mathsf B-\mathsf B^0)^T\xi_i\|^2
 \le C(h^2+\delta).
\end{equation*}

The first sum before the factor two is at most $h^2$ by orthogonality and the slope bound. Interchanging the lists gives the column estimate.

For the quadratic part of the kernel use the feature $xx^T/|x|$, whose matrix inner product with the corresponding feature of the other argument is multiplied by $\mu^2/2$. Its derivative at unit $x$ is
\begin{equation*}
T(x,y)=yx^T+xy^T-(x\cdot y)xx^T .
\end{equation*}

Let $\widetilde y_i=y_{a(i)}$. Write $Y$ and $Z'$ for the matrices with columns $\sqrt{\lambda_i}\widetilde y_i$ and $\sqrt{\lambda_i}(u_i\cdot\widetilde y_i)u_i$ respectively. Then
\begin{equation*}
\|Y\|_F=Y_0,\qquad
 \|Z'\|_F^2\le\sum_a(\mathcal A_a/R_a)|y_a|^2\le C\delta Y_0^2,
\end{equation*}
using $|u_i\cdot y_a|\le s_i|y_a|$ and \eqref{T2}, \eqref{T4}. Put
\begin{equation*}
\mathcal T_a=\sum_{i\in N_a}\lambda_i[T(u_i,y_a)-T(e_a,y_a)] .
\end{equation*}

Since $e_a\cdot y_a=0$,
\begin{equation*}
\sum_a \mathcal T_a=(\mathsf B-\mathsf B^0)Y^T+Y(\mathsf B-\mathsf B^0)^T-\mathsf B(Z')^T .
\end{equation*}

The inequality $\|PQ^T\|_F\le\|P\|_{\rm op}\|Q\|_F$ and invariance under transposition bound this sum in Frobenius norm by $C\sqrt\delta\,Y_0$. The contribution of the quadratic kernel for distinct axes is exactly
\begin{equation*}
\tfrac{\mu^2}{2}\left(\left\|\sum_a \mathcal T_a\right\|_F^2-\sum_a\|\mathcal T_a\|_F^2\right)
 \le C\delta Y_0^2 .
\end{equation*}

For the remainder $q^4 j_4(q)$ we have $|q_{ij}|\le2h+h^2$ on distinct axes. Each mixed derivative of the corresponding kernel in directions $\widetilde y_i,\widetilde y_j$ is bounded by $Cq_{ij}^2|\widetilde y_i||\widetilde y_j|$ since at most two powers of $q$ are lost. For each of the four list choices, sum with weights $\lambda_i\lambda_j$ using $2|\widetilde y_i||\widetilde y_j|\le|\widetilde y_i|^2+|\widetilde y_j|^2$. The row and column estimates give $C(h^2+\delta)Y_0^2$. Together with the within-axis estimate this proves \eqref{T9}.

\subsection{Approximation in the derivative range}

On $N_a$ put $x_i=e_a+v_i$, $\nu_a=M_a/R_a$ and set
\begin{equation*}
H_a=\sum_{i\in N_a}\lambda_i\left[\phi(x_i)-\tfrac12D\phi(x_i)(v_i+\nu_a)\right],
 \qquad G_a=\sum_{i\in N_a}\lambda_i\phi(x_i).
\end{equation*}

Expanding $\mathfrak w_a(v_i)$ and using $\sum_{i\in N_a}\lambda_i v_i=\nu_a$ gives
\begin{equation*}
\bar H_a-F(e_a)=\bar W_a/R_a
 -\tfrac12\sum_{i\in N_a}\lambda_i[DF(x_i)-DF(e_a)]\nu_a .
\end{equation*}

Multiply by $\omega_a$ and sum. In \eqref{T9} take $y_a=\omega_a \nu_a$. The second term has norm at most
\begin{equation*}
C\sqrt{h+\delta}\,\|M\|_2\le C\varepsilon\delta
\end{equation*}
by \eqref{T4} and $\delta\le h$. By \eqref{T7} and the bound on $U$ the resulting norm of $\sum_a\omega_a(\bar H_a-F(e_a))$ is at most $[0.51(1+C\varepsilon)/(1-\varepsilon)+C\varepsilon]\delta$.

To match the mean put $\gamma_a=(\mu-\mathbb E H_a)/\mathbb E G_a$. We have $\mathbb E G_a\ge\mu$ and
\begin{equation*}
\mathbb E\phi(x_i)=\mu\sqrt{1+s_i^2},\qquad
 \mathbb E D\phi(x_i)(v_i+\nu_a)=\mu(s_i^2+v_i\cdot \nu_a)/|x_i| .
\end{equation*}

Since $\sqrt{1+s_i^2}-1\le s_i^2/2$ and $\sum_{i\in N_a}\lambda_i |v_i\cdot \nu_a|\le\sqrt{\mathcal A_a/R_a}\,|\nu_a|\le \mathcal A_a/R_a$, we obtain $|\gamma_a|\le 3\mathcal A_a/(2R_a)$. Thus $\Gamma_a=\omega_a\gamma_a$ satisfies $\|\Gamma\|_2\le C\|\mathcal A\|_2\le C\varepsilon\delta$ by \eqref{T4}. The centred correction obeys
\begin{equation*}
\left\|\sum_a\Gamma_a\bar G_a\right\|_2^2
 \le C\sum_{i,j}\lambda_i\lambda_j|\Gamma_{a(i)}\Gamma_{a(j)}|(u_i\cdot u_j)^2
 \le C\|\Gamma\|_2^2 ,
\end{equation*}
where $i,j$ range over near rows. Indeed $|x_i|\le2$ and $J(q)\le Cq^2$. The full weighted row sums $\sum_j\lambda_j(u_i\cdot u_j)^2=\|\mathsf B^Tu_i\|^2$ are bounded by $C$, so the second inequality follows by bounding twice each absolute product by the sum of squares. Consequently
\begin{equation*}
H=\sum_a\omega_a(H_a+\gamma_a G_a),\qquad
 \mathbb E H=\mu A_*=\mathbb E G_*,\qquad
 \|H-G_*\|_2\le\left[0.51\frac{1+C\varepsilon}{1-\varepsilon}+C\varepsilon\right]\delta .
\end{equation*}

All constants in this last bound are independent of $\varepsilon,h,c_0$ under the stated restrictions. First fix $\varepsilon$ so the bracket is below $0.8$, possible since it tends to $0.51$. Take $N=\lfloor C_1/\varepsilon^2\rfloor+1$ and the corresponding $h_{\min}$ from \eqref{T4}. Choose
\begin{equation*}
0<c_0\le\min\left\{h_{\min}^2,\frac{\varepsilon}{\kappa(C_2+\varepsilon h_{\min}^{-3/2})},\mu\right\}.
\end{equation*}

Then $S\le A_*+\delta/\mu\le2\kappa k$. The selected $h$ may vary with the rows. From here on constants may absorb fixed powers of $h_{\min}^{-1}$.

\subsection{A direction in the row parameters}

For $w(z)=|z|z$ the derivative at a nonzero row is $J_i=\sqrt{r_i}(I+u_i u_i^T)$, with $\|J_i^{-1}\|_{\rm op}\le r_i^{-1/2}$ and $J_i z_i/2=w_i$. Set $J_i=0$ at zero. In oriented coordinates put
\begin{equation*}
d_i=\omega_a\lambda_i[(1+\gamma_a)x_i-(v_i+\nu_a)/2]\quad(i\in N_a),
 \qquad d_i=0\quad\text{otherwise}.
\end{equation*}

Since $w_i=p_i x_i$ on near rows and $D\phi(x_i)x_i=\phi(x_i)$, we have $\sum_{i:r_i>0} D\phi(w_i)d_i=H$. Undoing a reversal negates both $w_i,d_i$ and leaves $J_i$ unchanged, preserving this identity. Take
\begin{equation*}
\Xi_i=J_i^{-1}(w_i-d_i)\quad(r_i>0),\qquad \Xi_i=0\quad(r_i=0).
\end{equation*}

Then $DG[\Xi]=G-H$ and $\|g-DG[\Xi]\|_2=\|H-G_*\|_2\le0.8\delta$.

For a near row, in oriented coordinates,
\begin{equation*}
w_i-d_i=\lambda_i\left[(R_a-\omega_a-\omega_a\gamma_a)x_i+
                 \tfrac12\omega_a(v_i+\nu_a)\right],\qquad
 \lambda_i\le 2\kappa r_i .
\end{equation*}

It follows that
\begin{equation*}
|\Xi_i|^2\le C r_i[(R_a-\omega_a)^2+\gamma_a^2+s_i^2+|M_a|^2].
\end{equation*}

By \eqref{T2}, \eqref{T4} and the fixed lower bound on $h$, $\|R-\omega\|_2+\|M\|_2+\|\gamma\|_2\le C\delta$. Since $r_i\le2p_i$ in the caps and $R_a\le(1+\varepsilon)\kappa$, the sum over near rows is at most
\begin{equation*}
C(\delta^2+\sum_a \mathcal A_a)\le C(\delta^2+\sqrt k\,\|\mathcal A\|_2)\le C\sqrt k\,\delta .
\end{equation*}

On every other row $\Xi_i=z_i/2$, and
\begin{equation*}
\sum_{i\notin\cup_a N_a}r_i\le S-\sum_a R_a
 \le |S-A_*|+\sqrt k\,\|R-\omega\|_2\le C\sqrt k\,\delta .
\end{equation*}

This proves \eqref{T1}. Since $\delta^{3/2}=2^{3/4}L^{3/4}$, there is $c_L>0$ depending only on $\kappa$ such that $\|\nabla L\|\ge c_L k^{-1/4}L^{3/4}$ for $\delta\le c_0$, including $\delta=0$.

\subsection{ReLU}

Use the original signed rows and put
\begin{equation*}
\zeta=b-b_*+\tfrac12\left(\sum_i w_i-\sum_a\omega_a e_a\right).
\end{equation*}

By $t_+=(|t|+t)/2$ the residual is $g/2+\zeta^TX$. The two terms are orthogonal by parity and $\mathbb E(\zeta^TX)^2=|\zeta|^2$. Therefore
\begin{equation*}
\mathcal L=L/4+|\zeta|^2/2,\qquad
 \nabla_b\mathcal L=\zeta,\qquad
 \nabla_{z_i}\mathcal L=\nabla_{z_i}L/4+J_i^T\zeta/2 .
\end{equation*}

Since $\|J_i\|_{\rm op}\le2\sqrt{r_i}$, the stacked odd contribution to the row gradient has squared norm at most $S|\zeta|^2$. With $D_*=\|\nabla\mathcal L\|$, we have
\begin{equation*}
|\zeta|\le D_*,\qquad \|\nabla L\|/4\le D_*+\sqrt S\,|\zeta|\le(1+\sqrt S)D_* .
\end{equation*}

Choose $c=\min(c_0^2/8,1/2)$. At $\mathcal L\le c$ we have $\delta\le c_0$ in both models and $|\zeta|\le1$ for ReLU. Subadditivity of the power $3/4$ and $S\le2\kappa k$ give for ReLU
\begin{equation*}
\mathcal L^{3/4}\le L^{3/4}+|\zeta|
 \le\left[4c_L^{-1}k^{1/4}(1+\sqrt{2\kappa k})+1\right]D_*
 \le C k^{3/4}D_* .
\end{equation*}

Taking $c'$ small enough for both models proves the gradient inequality.

\subsection{Existence and convergence of the flow}

The gradient field is locally Lipschitz. At each parameter fix $g$ and define $h_g(u)=\langle g,\phi(u)\rangle$ for unit $u$. Applying $\langle g,\cdot\rangle$ to the radial and angular derivatives of the row output $|z_i|^2\phi(u_i)$ yields
\begin{equation*}
\nabla_{z_i}L=|z_i|\left(2h_g(u_i)u_i+\nabla_{\!S}h_g(u_i)\right)
 \qquad(z_i\ne0),
\end{equation*}
where $\nabla_{\!S}$ denotes the tangential gradient. In dimension one its value is zero. On unit pairs the uncentred kernel is $K+\mu^2$. It and its tangential gradient are bounded and jointly Lipschitz by the kernel formulas and the Lipschitz dependence of the tangent projection on the direction.

In the row gradient each student summand thus has the form $|z_i||z_j|^2$ times a bounded Lipschitz function of $u_i,u_j$, and each teacher summand has the factor $|z_i|\omega_a$. For nonzero $x,y$,
\begin{equation*}
|y|\,|\widehat x-\widehat y|\le |x-y|+\big||x|-|y|\big|\le2|x-y| .
\end{equation*}

Consequently $|x|^p$ times a bounded Lipschitz function of $\widehat x$ extends by zero to a locally Lipschitz function for $p=1,2$. Applying this in each slot separately covers also $i=j$ by restriction to the diagonal. Thus the even field is locally Lipschitz through zero, as is $J_i$ by the same estimate. The formulas for $\zeta$ and the ReLU gradients give the result for the full field.

Local existence and uniqueness follow from the finite-dimensional existence and uniqueness theorem for locally Lipschitz vector fields. Zero rows have zero velocity and remain zero by uniqueness. Along the solution
\begin{equation*}
\dot{\mathcal L}=-\|\nabla\mathcal L\|^2,\qquad
 S\le A_*+\delta/\mu,\qquad \delta^2\le8\mathcal L .
\end{equation*}

The row parameters are therefore bounded on the forward interval of existence. In the ReLU case $|b-b_*|\le|\zeta|+(S+A_*)/2$ and $|\zeta|\le\sqrt{2\mathcal L}$. A bounded trajectory stays in a compact ball on which the field is bounded, so it has a limit at any finite terminal time and can be continued there. This gives global forward existence.

If $\mathcal L(t_0)\le c$, the sublevel persists. While the loss is positive,
\begin{equation*}
\begin{aligned}
 (\mathcal L^{-1/2})'
 &=\frac{\|\nabla\mathcal L\|^2}{2\mathcal L^{3/2}}
 \ge \tfrac12(c')^2 k^{-2\alpha},\\
 -(\mathcal L^{1/4})'
 &=\frac{\|\nabla\mathcal L\|^2}{4\mathcal L^{3/4}}
 \ge \tfrac14 c' k^{-\alpha}\|\nabla\mathcal L\|.
\end{aligned}
\end{equation*}

At zero loss the gradient vanishes and the flow is stationary. Integrating the first inequality proves the stated decay bound. For $\tau=2^{-584}k^{-110}$ and positive loss at $t_0$, the additional time until $\mathcal L\le\tau$ is at most
\begin{equation*}
\frac{2k^{2\alpha}}{(c')^2}
 \left(\tau^{-1/2}-\mathcal L(t_0)^{-1/2}\right)_+
 \le \frac{2^{293}}{(c')^2}k^{55+2\alpha}
 \le \frac{2^{293}}{(c')^2}k^{113/2}.
\end{equation*}

For zero loss this time is zero. Integrating the second inequality, up to the first zero if necessary, bounds the remaining length by
\begin{equation*}
\int_{t_0}^\infty\|\dot\theta(t)\|\,dt
 \le 4k^\alpha\mathcal L(t_0)^{1/4}/c' .
\end{equation*}

Thus the parameters are Cauchy at infinity. By continuity and the decay bound their limit has zero loss. The student and teacher functions then agree everywhere by continuity in the input and full Gaussian support. $\square$

\typeout{==appI==}\section{Proof of Theorem~\ref{thm:mass}}\label{app:I}
Let $X\sim N(0,I_d)$, let $e_1,\ldots,e_k$ be orthonormal, $1\le k\le d$, and let $b_*$ be arbitrary. Use any finite number of rows and train all student parameters by Euclidean gradient flow for
\[
 \mathcal L=\tfrac12\mathbb E(f-f_*)^2,\qquad
 f=b^TX+\sum_i |z_i|(z_i^TX)_+,\qquad
 f_*=b_*^TX+\sum_a(e_a^TX)_+ .
\]
Write $r_i=|z_i|^2$, $S=\sum_i r_i$, and $u_i=z_i/|z_i|$ for nonzero rows. Zero rows are omitted in directional sums.

\begin{restated}[Theorem~\ref{thm:mass}, in the form proved]
There are absolute constants $\vartheta,c_1,c>0$ such that
\begin{equation*}
 \min_{a\le k}\sum_{i:\ |u_i\cdot e_a|\ge(1+\vartheta^2)^{-1/2}}r_i\ge1-\vartheta,
 \qquad \|\nabla\mathcal L\|\le c_1/k \tag{MA}\label{MA}
\end{equation*}
imply $\mathcal L\le c$. From any state with $\mathcal L\le c$ the parameters converge to an exact fit. The sublevel can be taken inside any prescribed smaller absolute basin by decreasing $c,c_1$. Both poles count together. There is no separate upper mass, sign or transverse covariance hypothesis.
\end{restated}

\begin{remark}[Critical points]\label{rem:critical}
The last subsection of this appendix gives $\|\nabla\mathcal L\|\ge c''k^{-3/4}\mathcal L^{3/4}$ on the sublevel $\mathcal L\le c$. At a critical point that satisfies the hypotheses of the theorem, $\|\nabla\mathcal L\|=0\le c_1/k$, so $\mathcal L\le c$, and the gradient inequality gives $\mathcal L=0$. This is the statement of Theorem~\ref{thm:mass} on critical points. Here $c$ is taken at most the sublevel $c_{\rm sub}$ of the last subsection and at most the threshold $c_*$ of Theorem~\ref{thm:thr}, and $c_1$ is chosen afterwards.
\end{remark}

\subsection{Normalization}

Let $\mu=\sqrt{2/\pi}$, $\tilde\phi(x)=|x^TX|/\mu$, $w_i=|z_i|z_i$, and put
\begin{equation*}
\begin{aligned}
&G=\sum_i\tilde\phi(w_i),\quad G_*=\sum_a\tilde\phi(e_a),\quad
 g=G-G_*,\quad \mathsf D=\|g\|_{L^2},\\
&\varsigma=\|\nabla_Z(\mathsf D^2/2)\|,\qquad
 \zeta=b-b_*+(\sum_i w_i-\sum_a e_a)/2.
\end{aligned}
\end{equation*}

Write $\mathrm d$ for differentials. At a nonzero row $J_i=\mathrm dw_i=\sqrt{r_i}(I+u_i u_i^T)$, and at zero $J_i=0$. The even row output also has derivative zero at zero by its quadratic norm bound. Elsewhere $\mathrm d\tilde\phi(x)y=\operatorname{sign}(x^TX)y^TX/\mu$ in $L^2$ by dominated convergence. Parity gives
\begin{equation*}
\mathcal L=\mu^2 \mathsf D^2/8+|\zeta|^2/2,\qquad
 \nabla_b\mathcal L=\zeta,\qquad
 \nabla_{z_i}\mathcal L=\tfrac{\mu^2}4\nabla_{z_i}(\mathsf D^2/2)+J_i^T\zeta/2.
\end{equation*}

Consequently $\varsigma\le C(1+\sqrt S)\|\nabla\mathcal L\|$. All $C$ below are absolute and may increase. We may reverse rows independently in the even calculation.

For $q=\widehat x\cdot\widehat y$ (hats mean normalization),
\begin{equation*}
\langle\tilde\phi(x),\tilde\phi(y)\rangle=|x||y|(1+J(q)),\quad
 J(q)=\sqrt{1-q^2}+q\arcsin q-1,\quad b_J=J(1)=\pi/2-1 .
\end{equation*}

Indeed in the Gaussian plane the squared radius has mean two and the integral of $|\cos t\cos(t-\theta)|$ over a period is $2(\sin\theta+(\pi/2-\theta)\cos\theta)$ by splitting at the zeros, for $\theta=\arccos q$. Collinear pairs follow directly. Integrating $J'=\arcsin$ gives positive even coefficients starting with $1/2,1/24$, summing to $b_J$ by continuity and monotone convergence. Thus $q^2/2\le J(q)\le b_J q^2$. Use the isometric representation
\begin{equation*}
\tilde\phi(x)=\left(|x|,\ \frac{xx^T}{\sqrt2|x|},\ F_H(x)\right),\qquad
 H(q)=J(q)-q^2/2,
\end{equation*}
where $F_H$ has kernel $|x||y|H(q)$. Take the direct sum of $|x|\widehat x^{\otimes j}$ weighted by the square roots of the coefficients for $j\ge4$. Equality of Gram matrices gives an isometry on the closed feature span, hence also for derivatives. Centring (denoted by a bar) removes the first component. In particular with $C_z=\sum_i r_i u_iu_i^T$, $\Pi_T=\sum_a e_ae_a^T$ and $E=C_z-\Pi_T$,
\begin{equation*}
|S-k|+\|E\|_F+
 \left\|\sum_i r_i u_i^{\otimes4}-\sum_a e_a^{\otimes4}\right\|_F\le C\mathsf D.       \tag{M1}\label{M1}
\end{equation*}

\subsection{Preliminary bounds}

For unit $u$ put $h(u)=\langle g,\tilde\phi(u)\rangle=S-k+\sum_i r_iJ(u\cdot u_i)-\sum_a J(u\cdot e_a)$. Radial and angular differentiation gives
\begin{equation*}
\varsigma^2=\sum_i r_i(4h_i^2+|\nabla_s h_i|^2),\qquad h_i=h(u_i),
\end{equation*}
where $\nabla_s$ is spherical. In particular $h_i\ge S-k-b_J$. If $S>2k$ this implies $\varsigma\ge(1-b_J)S^{3/2}$, incompatible with the comparison $\varsigma\le C(1+\sqrt S)\|\nabla\mathcal L\|$ for sufficiently small $c_1$. Under \eqref{MA} we therefore have $S\le2k$ and $\varsigma\le Cc_1/\sqrt k$.

For now assume only the mass hypothesis and $\varsigma\le\vartheta$, with $\vartheta$ sufficiently small. Call the indicated caps inner caps. They are disjoint, so $S\ge(1-\vartheta)k$ and $S-k\le b_J+C\vartheta$. We establish
\begin{equation*}
\Lambda=\|C_z\|_{\rm op}\le C,\quad |S-k|\le C\vartheta,\quad
 \left|\sum_{\text{inner }a}r_i-1\right|
 +\sum_{i\notin\text{inner }a}r_i u_{ia}^2\le C\vartheta,\qquad u_{ia}=u_i\cdot e_a. \tag{M2}\label{M2}
\end{equation*}

Take a unit top eigenvector $n$, $t_i=u_i\cdot n$, $q_{ij}=u_i\cdot u_j$. Pair the gradient of $x\mapsto\langle g,\tilde\phi(x)\rangle$ at each $u_i$ with $r_i t_i n$ and sum. Its absolute value is at most $\varsigma\sqrt\Lambda$ by Cauchy-Schwarz, since the gradient at $u_i$ is $h_iu_i+\nabla_sh_i$. The gradient equals
\begin{equation*}
(S-k)u_i+\sum_j r_j[(\sqrt{1-q_{ij}^2}-1)u_i+\arcsin(q_{ij})u_j]
 -\sum_a[(\sqrt{1-u_{ia}^2}-1)u_i+\arcsin(u_{ia})e_a].
\end{equation*}

The student arcsine sum contributes at least $|\sum r_i t_i u_i|^2=\Lambda^2$, since each higher power is a tensor Gram matrix with positive coefficient. The term $(S-k)u_i$ gives $(S-k)\Lambda\ge-(k-S)_+\Lambda$. The student square root costs at most $2(k-S+b_J)\Lambda+\varsigma\sqrt\Lambda$ by $\sum_jr_j q_{ij}^2\le2(h_i+k-S+b_J)$ and $\sum r_i t_i^4\le\Lambda$. The teacher square root helps. The teacher linear term costs at most $\Lambda$ and its arcsine remainder at most $C\Lambda$, since $|\arcsin y-y|\le C|y|^3$ and
\begin{equation*}
\sum_i r_i(\sum_a |n\cdot e_a|\,|u_{ia}|^3)^2
 \le\sum_a(n\cdot e_a)^2\sum_i r_i u_{ia}^2\le\Lambda .
\end{equation*}

Thus $\Lambda\le C(1+(k-S)_+)$ by division when $\Lambda\ge1$.

Let $C_0\ge1$ be the absolute constant in $\Lambda\le C_0(1+(k-S)_+)$ from the preceding paragraph, and assume
\[
 \vartheta\le\vartheta_0:=\min\Big\{\tfrac12,\ \frac1{6(1+C_0)}\Big\}.
\]
Put $x_0=(k-S)_+$. The constants below are chosen in this order: $C_0$, then $\vartheta_0$, then $C_1,C_2$; none of them depends on $k$, $d$ or the number of rows. Every later smallness requirement on $\vartheta$ only decreases $\vartheta$, so it is compatible with what follows.

\emph{A row with small residual in each inner cap.} Fix $a$ and let $\varrho_a$ be the sum of $r_i$ over inner cap $a$, so $\varrho_a\ge1-\vartheta\ge\frac12$. Since $\sum_i r_ih_i^2\le\varsigma^2/4\le\vartheta^2/4$, the inner cap $a$ contains a row $i_a$ with $h_{i_a}^2\le\vartheta^2/(4\varrho_a)\le\vartheta^2/2$. Otherwise every row of the cap would have $h_i^2>\vartheta^2/(4\varrho_a)$ and the sum of $r_ih_i^2$ over the cap would exceed $\vartheta^2/4$.

\emph{The spherical gradient of $h$.} Since $J'=\arcsin$, for unit $u$
\[
 \nabla_s h(u)=(I-uu^T)\Big[\sum_i r_i\arcsin(u\cdot u_i)\,u_i-\sum_a\arcsin(u\cdot e_a)\,e_a\Big].
\]
For a unit vector $n$, the Cauchy-Schwarz inequality and $|\arcsin y|\le\frac\pi2|y|$ give
\[
 \Big|n\cdot\sum_i r_i\arcsin(u\cdot u_i)u_i\Big|
 \le\frac\pi2\Big(\sum_ir_i(u\cdot u_i)^2\Big)^{1/2}\Big(\sum_ir_i(n\cdot u_i)^2\Big)^{1/2}\le\frac\pi2\Lambda,
\]
and the teacher part has norm at most $\frac\pi2(\sum_a(u\cdot e_a)^2)^{1/2}\le\frac\pi2$. Hence $|\nabla_sh|\le\frac\pi2(1+\Lambda)$ on the whole sphere. The function $h$ is even, and of class $C^1$ on the sphere because $J\in C^1[-1,1]$. The row $i_a$ lies in the inner cap, so its geodesic distance to the nearer of $\pm e_a$ is at most $\arctan\vartheta\le\vartheta$. Therefore
\[
 |h(e_a)|\le|h_{i_a}|+\tfrac\pi2(1+\Lambda)\vartheta\le3\vartheta(1+\Lambda)\qquad(\text{all }a).
\]

\emph{Averaging over the axes.} For orthonormal $e_a$ and unit $u_i$ we have $\sum_bJ(e_a\cdot e_b)=b_J$ and $\sum_aJ(u_{ia})\le b_J\sum_au_{ia}^2\le b_J$. Hence
\[
 \sum_a h(e_a)=k(S-k)+\sum_ir_i\sum_aJ(u_{ia})-kb_J\le(S-k)(k+b_J).
\]
Dividing by $k$ and using the bound on $|h(e_a)|$,
\[
 -3\vartheta(1+\Lambda)\le(S-k)(1+b_J/k).
\]
If $S\ge k$ then $x_0=0$. If $S<k$ the inequality gives $x_0\le x_0(1+b_J/k)\le3\vartheta(1+\Lambda)\le3\vartheta(1+C_0+C_0x_0)$. Since $3C_0\vartheta\le\frac12$ we can absorb the term with $x_0$ on the right:
\[
 x_0\le C_2\vartheta,\quad C_2:=6(1+C_0),\qquad \Lambda\le C_0(1+x_0)\le2C_0,
\]
where $x_0\le C_2\vartheta\le1$ by the choice of $\vartheta_0$. Consequently $|h(e_a)|\le C_1\vartheta$ with $C_1:=3(1+2C_0)$.

\emph{The field at the axes.} By the definition of $h$ and $J(e_a\cdot e_b)$,
\begin{equation*}
 \sum_ir_iJ(u_{ia})=b_J-(S-k)+h(e_a).\tag{$\ast$}
\end{equation*}
For rows of the inner cap $a$ we have $|u_{ia}|\ge(1+\vartheta^2)^{-1/2}$. The function $J$ is even and increasing on $[0,1]$ with $J'\le\pi/2$, and $1-(1+\vartheta^2)^{-1/2}\le\vartheta^2/2$, so $J(u_{ia})\ge b_J-\pi\vartheta^2/4=:b_J-\beta$, and $b_J-\beta>0.37$ because $\vartheta\le\frac12$. All other rows contribute non-negatively to $(\ast)$. With $\varrho_a\ge1-\vartheta$ the left side of $(\ast)$ is at least $(1-\vartheta)(b_J-\beta)$ from the inner cap alone, and the right side is at most $b_J+(C_1+C_2)\vartheta$. This gives the four bounds of \eqref{M2}:
\begin{itemize}
\item $S-k=b_J+h(e_a)-\sum_ir_iJ(u_{ia})\le b_J+C_1\vartheta-(1-\vartheta)(b_J-\beta)\le(C_1+2)\vartheta$. Together with $k-S\le x_0\le C_2\vartheta$ this gives $|S-k|\le(C_1+C_2+2)\vartheta$.
\item $\varrho_a(b_J-\beta)\le b_J+(C_1+C_2)\vartheta$, hence $\varrho_a-1\le(C_1+C_2+1)\vartheta/0.37\le3(C_1+C_2+1)\vartheta$. With $\varrho_a\ge1-\vartheta$ this bounds $|\varrho_a-1|$.
\item $\sum_{i\notin\text{inner }a}r_iJ(u_{ia})\le b_J+(C_1+C_2)\vartheta-(1-\vartheta)(b_J-\beta)\le(C_1+C_2+2)\vartheta$, and $J(y)\ge y^2/2$ gives $\sum_{i\notin\text{inner }a}r_iu_{ia}^2\le2(C_1+C_2+2)\vartheta$.
\item $\Lambda\le2C_0$.
\end{itemize}
This proves \eqref{M2}, with an absolute constant $C$ that depends only on $C_0$.

\subsection{Moments and a common scale}

Take fixed disjoint caps $I_a$ of slope at most $h_0=1/16$, and call their complement $I_*$. Orient each cap toward its axis and write
\begin{equation*}
u_i=c_i(e_a+v_i),\quad v_i\perp e_a,\quad s_i=|v_i|,\quad
 c_i=(1+s_i^2)^{-1/2},\quad p_i=r_i c_i.
\end{equation*}

Set $(P_a,Z_a,E_a)=\sum_{I_a}p_i(1,v_i,s_i^2)$, $V=\sum_{a,i\in I_a}p_i v_i v_i^T$, $V_*=\sum_{I_*}r_i u_i u_i^T$. Use $\ell^2$ norms for indexed families, equivalently Frobenius norms for vector columns. We have
\begin{equation*}
\|P-\mathbf1\|_2+\|Z\|_2+\|(E_a)_a\|_2+\|V\|_F+\|V_*\|_F\le C\mathsf D.       \tag{M3}\label{M3}
\end{equation*}

Indeed $d_a=\sum_i r_i u_{ia}^2(1-u_{ia}^2)$ has family norm $O(\mathsf D)$ by diagonal subtraction in \eqref{M1}. It controls $\sum_{i\notin I_a}r_i u_{ia}^2+\sum_{I_a}r_i s_i^2$ up to an absolute factor. This and the quadratic diagonal bound the masses and second moments. The fourth tensor slices with three slots fixed at $e_a$, projected off $e_a$ in the fourth, differ from $Z_a$ by $O(d_a)$ since $|c_i^4-c_i|\le Cs_i^2$ and outside $|u_{ia}|^3\le u_{ia}^2$. The squared slice norms sum to $O(\mathsf D^2)$. In the quadratic expansion the axial and cross terms thus have combined Frobenius norm $O(\mathsf D)$ after subtracting $\Pi_T$, using $|c_i^2-c_i|\le Cs_i^2$ and orthogonality in one slot. What remains dominates $V_*+V/2$ in positive semidefinite order, which preserves the Frobenius norm inequality by taking traces.

For dyadic $t=h_0 2^{-l}$, $l\ge0$, let $m_a(t)$ sum $p_i$ in $t/2<s_i\le t$. Then
\begin{equation*}
\sum_{a,t}t^3m_a(t)^2\le C\mathsf D^2.                                          \tag{M4}\label{M4}
\end{equation*}

Take $\chi(y)=16(y-1)^2(2-y)^2$ on $[1,2]$, zero elsewhere, and $\varphi$ the normal density. The tests $t^{-2}\chi''(x/t)/\varphi(x)$ in $x=e_a^TX$ have norm at most $Ct^{-3/2}$ and are orthogonal by disjoint interiors or independence and zero mean. Conditional on $Y=X-xe_a$, teachers are affine on the test interval. Integrating by parts twice, the pairing with a student row is $2r_i|u_{ia}|\mathbb E\chi(-u_i^TY/(tu_{ia}))/\mu$ or zero if $u_{ia}=0$. All contributions are nonnegative and on the shell the normal argument has standard deviation in $[1/2,1]$. Bessel's inequality gives \eqref{M4}.

Fix small $\varepsilon>0$. At a dyadic scale $h\le\min(\varepsilon,1/32)$ write
\begin{equation*}
N_a=\{i\in I_a:s_i\le h\},\quad
 (R_a,M_a,\mathcal A_a)=\sum_{N_a}p_i(1,v_i,s_i^2),\qquad B_a=P_a-R_a .
\end{equation*}

Among the first $\lceil C/\varepsilon^2\rceil$ eligible scales one can choose a common $h$ with
\begin{equation*}
\|\mathcal A\|_2/\sqrt h+\sqrt h\,\|M\|_2+h^{3/2}\|B\|_2\le\varepsilon \mathsf D.            \tag{M5}\label{M5}
\end{equation*}

Indeed with $d_a(t)=t^{3/2}m_a(t)$ the three entries before family norms are bounded by
\begin{equation*}
\sum_{t\le h}(t/h)^{1/2}d_a(t),\quad
 \sqrt h|Z_a|+\sum_{t>h}(h/t)^{1/2}d_a(t),\quad
 \sum_{t>h}(h/t)^{3/2}d_a(t).
\end{equation*}

Their joint $\ell^2(a,h)$ norms are $O(\mathsf D)$ by the triangle inequality for shifted sequences and the geometric series, using \eqref{M3},\eqref{M4}. Average the squares. Denote the last candidate by $h_{\min}$. Require $\vartheta\le h_{\min}^2$. By \eqref{M2}, since $u_{ia}^2\ge1/2$ on $I_a$,
\begin{equation*}
|P_a-1|+|R_a-1|+B_a+E_a\le C\vartheta\le\varepsilon .                         \tag{M6}\label{M6}
\end{equation*}

Here the inner slopes contribute at most $\vartheta^2$ times the inner mass to $E_a$.

\subsection{Controlling the trapezoidal error}

For $v\perp e_a$, $s=|v|\le h$, define
\begin{equation*}
Q(v)=\tilde\phi(e_a+v)-\tilde\phi(e_a)-\mathrm d\tilde\phi(e_a)v,\quad
 W(v)=Q(v)-\tfrac12\mathrm dQ(v)v,\quad
 T(v)=Q(v)-(s/h)^2 Q(hv/s)
\end{equation*}
with zeros at $v=0$. Denote their $p_i$-weighted sums over $N_a$ by $Q_a,W_a,T_a$, respectively. We prove
\begin{equation*}
\left\|W\right\|\le(.51+C\varepsilon)\mathsf D,\qquad W=\sum_a\bar W_a/R_a.         \tag{M7}\label{M7}
\end{equation*}

With $Y$ as above, put $l=|v^TY|$. On the side opposite to $v^TY$ and $0<|x|<l$, the functions $\mu Q(v),\mu W(v)$ equal $2(l-|x|),l-2|x|$, respectively, vanishing elsewhere almost surely. For lengths $l\le l'$ on the same side, the two Lebesgue product integrals are $I_Q=2l^2l'-2l^3/3$ and $I_W=l^3/3\le I_Q/4$, with absolute product integral for $W$ at most $l^2l'\le I_Q$. Opposite sides give zero. In the span of the two slopes of dimension $n=1,2$ integrate the transverse radius $R$ at fixed direction, setting $|x|=Ry$. Relative to using the density at $x=0$, the integral of $R^{n+2}\exp(-(1+y^2)R^2/2)$ gives a factor $(1+y^2)^{-(n+3)/2}$ between $1-5h^2/2$ and one on the support. Thus each $W$ pairing is at most $(1/4+5h^2/2)/(1-5h^2/2)<.51^2$ times the $Q$ pairing. Positive weights give $\|W_a\|\le .51\|Q_a\|$.

The triangles also give $\|Q(v)\|\le Cs^{3/2}$ and $\mathbb E Q(v)\le Cs^2$ by bounded density. Consequently
\begin{equation*}
\begin{aligned}
&\|\bar T_a-Q_a\|\le C\mathcal A_a/\sqrt h,\qquad
 \|\mathrm dQ(v)y\|^2\le Cs|y|^2,\\
&|\langle\bar T(v),\mathrm d\tilde\phi(e_a)y\rangle|
 +|\langle\bar W(v),\mathrm d\tilde\phi(e_a)y\rangle|\le Cs^2|y|
 \quad (y\perp e_a).
\end{aligned}                                                   \tag{M8}\label{M8}
\end{equation*}

For the derivative use the sign change interval and $\mathbb E[l(y^TY)^2]\le Cs|y|^2$. The pairings use $\mathbb E[l^2|y^TY|]\le Cs^2|y|$ and the same bound after rescaling.

Here are the cross estimates needed to recover $U^2=\sum_a\|Q_a\|^2$ from $\mathsf D$. Pair either centred test at $v=sn$, $|n|=1$, with $\tilde\phi(y)$, obtaining $f_i(y)$ for test index $i$. This applies one of the functionals
\begin{equation*}
f(s)-f(0)-sf'(0)-(s/h)^2[f(h)-f(0)-hf'(0)],\qquad
 f(s)-f(0)-s(f'(s)+f'(0))/2
\end{equation*}
to $f(t)=K(e_a+tn,y)$ with $K(x,y)=|x||y|J(\widehat x\cdot\widehat y)$. Both kill quadratics, so Taylor's formula bounds them by $Chs^2\operatorname{Lip}(f'')$. For unit $y$ the Hessian in $x$ is
\begin{equation*}
|x|^{-1}[(|v'|-1)(I-uu^T)+v'v'^T/|v'|],\quad
 u=\widehat x,\quad v'=y-(u\cdot y)u .
\end{equation*}

This follows by differentiation and extends through the poles by continuity along lines, with the quotient zero at zero. The quotient is Lipschitz by bounded derivative off zero. Hence $|f_i(y)|\le Chs^2|y|$ everywhere. When $1/2\le|y|\le2$ and correlations along the segment are bounded away from $\pm1$, let $\Pi_i$ project onto $\operatorname{span}(e_a,n)$. Then
\begin{equation*}
|f_i(y)|\le Chs^2|\Pi_i y|^2,\qquad
 |\partial_z^2 f_i(y)|\le Chs^2(|\Pi_i z|^2+|\Pi_i y|^2|z|^2).
\end{equation*}

Indeed factor $(x\cdot y)^2$ from $K$. Three $t$ derivatives retain two factors bounded by $C|\Pi_i y|$, each replaceable by $C|\Pi_i z|$ on differentiation in $y$. The remaining smooth factor has bounded derivatives on this region. For the part from $H$ one can factor four powers, giving $|\partial_z f_i^H(y)|\le Chs^2|\Pi_i y|^2|z|$.

For two tests on distinct axes with slopes $sn,tm$ the pairing is bounded by
\begin{equation*}
Ch^2s^2t^2[(n\cdot e_b)^2+(m\cdot e_a)^2+(n\cdot m)^2]
\end{equation*}
by applying both Taylor bounds to the mixed derivative of order three in each variable. Each dot product factor or its derivatives is bounded by the sum of those three absolute inner products. Correlations are at most $2h+h^2$. Set $H_0=\sum_{a,i\in N_a}p_i s_i^2\Pi_i=\sum_a \mathcal A_a e_a e_a^T+V_N$ with $V_N=\sum_{a,i\in N_a}p_i v_i v_i^T\preceq V$, ignoring zero slopes. By \eqref{M3}, $\|H_0\|_F\le C\mathsf D$. The weighted cross bound sums to $O(h^2 \mathsf D^2)$ by expanding $\operatorname{tr}(H_0^2)$, also with factors $1/R_a,1/R_b$ by \eqref{M6}. From the diagonal bounds and \eqref{M5},
\begin{equation*}
\|\sum_a\bar T_a\|\le U+C\varepsilon \mathsf D,\qquad
 \|W\|\le .51 U/(1-\varepsilon)+Ch\mathsf D .                                      \tag{M9}\label{M9}
\end{equation*}

In $\sum_a\langle\bar T_a,g\rangle$ the total contribution from outside the respective fixed caps, including the other teachers, is $O(h\mathsf D^2)$. To see this, $I_*$ has fixed angular separation from the test segments since $h\le h_0/2$, and costs at most $Ch\operatorname{tr}(H_0 V_*)$. For other caps $b\ne a$ expand $f_i(e_b+v_j)$ through degree one at $e_b$, with correlations at most $h+h_0+hh_0$. Write $d_b'=e_b^TH_0 e_b$. The constant terms after teacher subtraction and the second order remainders cost at most
\begin{equation*}
Ch\left[\sum_b d_b'(|P_b-1|+E_b)+\operatorname{tr}(H_0 V)\right],
\end{equation*}
by the projected bounds above and $|\Pi_i(e_b+\xi v_j)|^2\le2|\Pi_i e_b|^2+2|\Pi_i v_j|^2$ for $0\le\xi\le1$. The linear part from $H$ costs $Ch\sum_b d_b'|Z_b|$. For the quadratic kernel each test gives $y^T L_i y/|y|$ with $L_i$ the functional applied to $xx^T/(2|x|)$. Its positive and negative parts are each dominated by $Chs_i^2\Pi_i$ by support and Taylor's bound. Thus $L'=\sum p_i L_i$ has $\|L'\|_F\le Ch\|H_0\|_F$. Including all axes the linear term is $2\sum_b Z_b^T L'e_b$ since $Z_b\perp e_b$. Deleting equal axes costs at most $Ch\sum_b \mathcal A_b|Z_b|$. These are all $O(h\mathsf D^2)$ by \eqref{M3}.

On axis $a$ the near sum minus teacher equals $Q_a+(R_a-1)\tilde\phi(e_a)+\mathrm d\tilde\phi(e_a)M_a$. The last two terms and remaining same-cap rows cost in total at most
\begin{equation*}
C\sum_a[h \mathcal A_a(|R_a-1|+B_a)+\mathcal A_a|M_a|]\le C\varepsilon \mathsf D^2
\end{equation*}
by the uniform test estimate, \eqref{M8}, $|R_a-1|\le |P_a-1|+B_a$, \eqref{M3} and \eqref{M5}. Against $Q_a$, replacing $\bar T_a$ by $Q_a$ costs $C\varepsilon\mathsf DU$ in sum by \eqref{M8}. Thus $U^2\le \mathsf D(U+C\varepsilon \mathsf D)+C\varepsilon(\mathsf D^2+\mathsf DU)$. Dividing by $U$ if $U>\mathsf D$ gives $U\le(1+C\varepsilon)\mathsf D$, proving \eqref{M7} by \eqref{M9}.

\subsection{The coherent displacement}

Let $\mathcal P$ be the orthogonal projection in the feature space onto the sum of the subspaces $\mathrm dF_H(e_a)e_a^\perp$. They are mutually orthogonal since $H'(0)=H''(0)=0$ by mixed differentiation. For $y\perp e_a$ the squared tangent norm is $b_J|y|^2$, by subtracting the quadratic tangent norm $|y|^2$ from $|y|^2/\mu^2$. Define column matrices
\begin{equation*}
Y_a=b_J^{-1}\sum_i r_i H'(u_{ia})(u_i-u_{ia}e_a),\qquad
 m_a=M_a/R_a,\qquad t=\|\mathcal P g\|.
\end{equation*}

Pairing with the tangents gives $t^2=b_J\|Y\|_F^2$. The teacher gives zero and row reversal preserves this formula. We need
\begin{equation*}
\|\mathcal P W\|\le C\varepsilon \mathsf D,\qquad
 \|mm^T-YY^T\|_F\le C\sqrt\vartheta\,\mathsf D .                                      \tag{M10}\label{M10}
\end{equation*}

For the first bound, pairing a single $\bar W(v)$ with the same-axis high degree tangent of a unit argument costs $Cs^2$ by \eqref{M8} after subtracting the quadratic component, which costs $Cs^3$ by the trapezoidal Taylor bound on the smooth matrix feature. On a different axis $b$, for $y\perp e_b$ the function tested along $x=e_a+\xi n$ is $H'(\xi(n\cdot e_b)/|x|)\,x\cdot y$. Its value and first derivative vanish at zero. At $s$ its value and $s$ times its derivative are bounded by $Cs^3|n\cdot e_b|^3|y|$ since $H''(q)=O(q^2)$ near zero. Summing gives a bound $C(\mathcal A_b+h e_b^T V e_b)$ for the pairing on each axis with unit argument. Take the family norm and use \eqref{M3},\eqref{M5}.

For the second bound write $|Q|_4=\|QQ^T\|_F^{1/2}$. Trace Cauchy-Schwarz gives $\|QR^T\|_F\le |Q|_4|R|_4$, hence the triangle inequality by expansion. Jensen gives $mm^T\preceq C V$. We show $|Y-m|_4\le C\sqrt{\vartheta \mathsf D}$.

\begin{itemize}

\item On $N_a$ the difference has column $\sum p_i[H'(c_i)/b_J-1/R_a]v_i$. The bracket is $O(s_i+\vartheta)$ since $\arcsin c_i=\pi/2-\arctan s_i$. Its weighted square sum is $O(\vartheta)$ by \eqref{M6}. Weighted Cauchy-Schwarz against any vector gives $QQ^T\preceq C\vartheta V$ for this difference matrix. The same holds for $I_a\setminus N_a$ by $B_a\le C\vartheta$.

\item For $I_*$ first omit the projections off $e_a$. For any $x$, $|x\cdot Q_a|^2\le C\vartheta\sum_{I_*}r_i u_{ia}^4(x\cdot u_i)^2$ by $|H'(q)|\le C|q|^3$ and \eqref{M2}. Summing gives $QQ^T\preceq C\vartheta V_*$. Restoring projections costs at most a factor two in $|\cdot|_4$ since $\sum_a|e_a^TQ_a|^4\le\sum_a|Q_a|^4\le\|Q^TQ\|_F^2$.

\item For other fixed caps $I_b$, $b\ne a$, split $u_i=c_i(e_b+v_i)$ in the vector factor. The transverse part before projection has $QQ^T\preceq C\vartheta V$ by the preceding Cauchy-Schwarz argument with $c_i v_i$ replacing that factor, and projections cost at most two again. The axial matrix in teacher coordinates has absolute column sums bounded by $C\sum_{b\ne a,i\in I_b}r_i|u_{ia}|^3$, at most both $C\vartheta$ by \eqref{M2} and $Ce_a^TVe_a$. Absolute row sums are at most $C\sum_{I_b}r_i s_i^2\le C\vartheta$ by \eqref{M6}. Its operator norm is therefore $O(\vartheta)$ by weighted Cauchy-Schwarz, and its Frobenius norm is $O(\mathsf D)$ by \eqref{M3}. Their product bounds its squared $|\cdot|_4$.

\end{itemize}

This proves the claimed difference bound by \eqref{M3}. Since $|m|_4\le C\sqrt \mathsf D$, expanding the product difference proves \eqref{M10}.

\subsection{A direction in parameter space}

For $i\in N_a$ put $\lambda_i=p_i/R_a$, $x_i=e_a+v_i$. Define
\begin{equation*}
\begin{aligned}
&G_a=\sum_{N_a}\lambda_i\tilde\phi(x_i),\qquad
 H_a=\sum_{N_a}\lambda_i[\tilde\phi(x_i)-\tfrac12\mathrm d\tilde\phi(x_i)(v_i+m_a)],\\
&\gamma_a=(1-\mathbb E H_a)/\mathbb E G_a,\qquad
 H_{\rm app}=\sum_a(H_a+\gamma_a G_a).
\end{aligned}
\end{equation*}

Here $|\gamma_a|\le C\mathcal A_a$ since $\mathbb E G_a\ge1$, $\mathbb E\tilde\phi(x)=|x|$, and $|m_a|^2\le \mathcal A_a/R_a$. The mean is exact. Writing $F=\bar\tilde\phi$, expand the trapezoidal expression using $\sum_{N_a}\lambda_i v_i=m_a$ to get
\begin{equation*}
H_{\rm app}-G_*=W-\tfrac12\sum_{a,i\in N_a}\lambda_i
 [\mathrm dF(x_i)-\mathrm dF(e_a)]m_a+\sum_a\gamma_a\bar G_a .              \tag{M11}\label{M11}
\end{equation*}

The last sum has norm $O(\varepsilon \mathsf D)$ by \eqref{M5}. Indeed $\sum\lambda_i u_i u_i^T\preceq C C_z$ has bounded operator norm, hence the $\lambda_j$-weighted row sums of $(u_i\cdot u_j)^2$ are bounded. Apply $J(q)\le Cq^2$, $|x_i|\le2$ and $2|\gamma_a\gamma_b|\le\gamma_a^2+\gamma_b^2$.

In the derivative difference sum the high degree component has squared norm at most $Ch\|m\|_F^2$. Within each axis use Jensen and \eqref{M8}. Across distinct axes, for either list of unit inputs $u_i$ or $e_{a(i)}$ on either side, the mixed derivative of the high degree kernel costs $Cq^2|m_a||m_b|$ for correlation $q$, since $|q|\le2h+h^2$ and $H$ vanishes to fourth order. The weighted sums of $q^2$ over other axes in each row and column are $O(h^2+\vartheta)$. At $e_a$ this follows by \eqref{M2} or orthogonality, and moving to $u_i$ costs at most a factor two and $Ch^2$ by bounded covariance. Use $2|m_a||m_b|\le |m_a|^2+|m_b|^2$ and $\vartheta\le h^2$. By \eqref{M5},\eqref{M6} this component costs $C\varepsilon \mathsf D$ in norm.

The matrix derivative at unit $u$ on $y$ is $[yu^T+uy^T-(u\cdot y)uu^T]/\sqrt2$, unchanged under positive scaling of the base point. In the first two terms replace $u_i-e_a$ by $v_i$. The error is $O(h^2\|m\|_F)$ in Frobenius norm since $u_i-e_a-v_i=(1-1/c_i)u_i$. Multiply the bounded operator with columns $\sqrt{\lambda_i}u_i$ by the transpose of the matrix with columns $\sqrt{\lambda_i}(1-1/c_i)m_a$. Likewise the last term costs $Ch\|m\|_F$ since $|u_i\cdot m_a|\le h|m_a|$. Thus the matrix part of the sum before the factor $-1/2$ equals $\sqrt2\,mm^T+O_F(\varepsilon \mathsf D)$.

Pair \eqref{M11} with $g$, whose matrix component is $E/\sqrt2$. By \eqref{M7},\eqref{M10}, \eqref{M1} and $E\succeq-I$,
\begin{equation*}
\begin{aligned}
 \langle g,H_{\rm app}-G_*\rangle
 &\le .51\mathsf D\sqrt{\mathsf D^2-t^2}-\tfrac12\operatorname{tr}(EYY^T)
        +C(\varepsilon+\sqrt\vartheta)\mathsf D^2\\
 &\le .51\mathsf D\sqrt{\mathsf D^2-t^2}+t^2/(2b_J)+C(\varepsilon+\sqrt\vartheta)\mathsf D^2 .
\end{aligned}
\end{equation*}

For $\mathsf D>0$ the leading coefficient after division by $\mathsf D^2$ is at most $1/(2b_J)+.51^2 b_J/2<.952$ by completing the square in $\sqrt{1-t^2/\mathsf D^2}$. All error constants so far are independent of the smallest scale. Choose $\varepsilon$ small, then the finite list in \eqref{M5}, then $\vartheta$ small for \eqref{M2},\eqref{M6}, $\vartheta\le h_{\min}^2$ and a total coefficient at most $.98$. The resulting inequality
\begin{equation*}
\langle g,G-H_{\rm app}\rangle\ge .02 \mathsf D^2                              \tag{M12}\label{M12}
\end{equation*}
also holds for $\mathsf D=0$.

In oriented coordinates take $d_i=\lambda_i[(1+\gamma_a)x_i-(v_i+m_a)/2]$ on $N_a$, zero elsewhere. Since $w_i=p_i x_i$ there and $\mathrm d\tilde\phi(x_i)x_i=\tilde\phi(x_i)$, these increments in $w$ give $H_{\rm app}$. Undo the orientations by reversing the corresponding increments as well. Set $D_i^{\rm par}=J_i^{-1}(w_i-d_i)$ on nonzero rows and zero otherwise. Then $\mathrm dG[D^{\rm par}]=G-H_{\rm app}$. As $|d_i|\le Cr_i$, $\|J_i^{-1}\|_{\rm op}\le r_i^{-1/2}$ and $S\le k+C\vartheta$, we have $\|D^{\rm par}\|\le C\sqrt k$. Pairing gives
\begin{equation*}
\mathsf D^2\le C\sqrt k\,\varsigma .
\end{equation*}

Under \eqref{MA} choose $c_1$ last, small enough that $\varsigma\le Cc_1/\sqrt k\le\vartheta$. Then $\mathcal L\le C c_1+c_1^2/2$, as small as any fixed positive threshold requires.

\subsection{Convergence on an absolute sublevel}

For completeness the same construction gives the local gradient bound. Here neither the mass hypothesis nor a gradient hypothesis is made. The first step is that \eqref{M1} alone gives \eqref{M2} when $\mathsf D$ is small.

\emph{\eqref{M2} from \eqref{M1}.} Let $K_1:=1+\sqrt2+\sqrt{24}<8$; by the isometric representation, the three terms on the left of \eqref{M1} are at most $\mathsf D$, $\sqrt2\,\mathsf D$ and $\sqrt{24}\,\mathsf D$, so \eqref{M1} holds with constant $K_1$. Write $T_4=\sum_ir_iu_i^{\otimes4}-\sum_ae_a^{\otimes4}$, fix $\vartheta\le h_0=1/16$ and assume
\[
 \mathsf D\le\mathsf D_0:=\vartheta^3/K_1 .
\]
Then $|S-k|\le K_1\mathsf D\le\vartheta^3$ and $\Lambda\le\|\Pi_T\|_{\rm op}+\|E\|_F\le1+K_1\mathsf D\le2$. For the rest put $d_a=\sum_ir_iu_{ia}^2(1-u_{ia}^2)=E_{aa}-(T_4)_{aaaa}$, where $E_{aa}=e_a^TEe_a=\sum_ir_iu_{ia}^2-1$. Then $|d_a|\le\|E\|_F+\|T_4\|_F\le K_1\mathsf D$. Let $I_a$ be the fixed cap of slope at most $h_0$ and $\delta_a:=\sum_{i\notin I_a}r_iu_{ia}^2+\sum_{i\in I_a}r_is_i^2$. Outside $I_a$ we have $1-u_{ia}^2\ge1/257$, and inside $u_{ia}^2(1-u_{ia}^2)=s_i^2/(1+s_i^2)^2\ge0.99\,s_i^2$, so
\[
 \delta_a\le257\,d_a\le257K_1\mathsf D .
\]
Since $u_{ia}^2=1/(1+s_i^2)$ on $I_a$, we have $0\le\sum_{I_a}r_i-\sum_{I_a}r_iu_{ia}^2=\sum_{I_a}r_is_i^2/(1+s_i^2)\le\delta_a$, and $\sum_{I_a}r_iu_{ia}^2=1+E_{aa}-\sum_{i\notin I_a}r_iu_{ia}^2$. Hence
\[
 \Big|\sum_{I_a}r_i-1\Big|\le K_1\mathsf D+2\delta_a\le515K_1\mathsf D .
\]
The inner cap of slope $\vartheta$ is contained in $I_a$, and the rows of $I_a$ outside it have $s_i>\vartheta$, so their total $r_i$ is at most $\vartheta^{-2}\sum_{I_a}r_is_i^2\le\vartheta^{-2}\delta_a$. Therefore, using $\mathsf D\le\vartheta^3/K_1$ and $\vartheta\le1/16$,
\[
 \Big|\sum_{\text{inner }a}r_i-1\Big|\le515K_1\mathsf D+257K_1\vartheta^{-2}\mathsf D\le260\vartheta,\qquad
 \sum_{i\notin\text{inner }a}r_iu_{ia}^2\le\delta_a+\vartheta^{-2}\delta_a\le259\vartheta .
\]
With $|S-k|\le\vartheta$ and $\Lambda\le2$ this is \eqref{M2}, with $C=520$. Only \eqref{M1} was used, and the constants do not depend on $k$.

\emph{The rest.} The gradient hypothesis and the mass hypothesis enter the proof only through \eqref{M2}, in the subsection Preliminary bounds. From \eqref{M3} to \eqref{M12} the proof uses \eqref{M2} (in \eqref{M6}, in the three bullets after \eqref{M10}, in the bound for the derivative difference sums, in the bound for the last sum of \eqref{M11}, and through $S\le k+C\vartheta$ in the bound for $D^{\rm par}$) and the kernel estimates. The constants are fixed in this order: $\varepsilon$ with $C\varepsilon\le0.014$ (the $C$ of the last estimate before \eqref{M12}, which uses the $C$ of \eqref{M2}), then the finite list of scales in \eqref{M5} and its last member $h_{\min}$, then $\vartheta\le\min\{\vartheta_0,h_0,h_{\min}^2\}$ so small that \eqref{M6} holds and $C\sqrt\vartheta\le0.014$, and only then the smallness $\mathsf D\le\mathsf D_0=\vartheta^3/K_1$. The constant $C$ of \eqref{M2} is the larger of the two constants obtained in the subsection Preliminary bounds and in the present one. All of these are absolute numbers. Since $\mathcal L\ge\mu^2\mathsf D^2/8$, we have $\mathsf D^2\le4\pi\mathcal L$, and $\mathsf D\le\mathsf D_0$ holds whenever
\[
 \mathcal L\le c_{\rm sub}:=\min\Big\{\frac12,\ \frac{\vartheta^6}{256\pi}\Big\}.
\]
The constant $c$ of the theorem is taken at most $c_{\rm sub}$ (and at most the threshold $c_*$ of Theorem~\ref{thm:thr}), and $c_1$ is chosen afterwards so that $Cc_1+c_1^2/2\le c$ and $Cc_1/\sqrt k\le\vartheta$. On $\{\mathcal L\le c_{\rm sub}\}$ we also have $S\le k+K_1\mathsf D\le2k$ and $|\zeta|^2\le2\mathcal L\le1$, as used below.

Now constants may depend on the fixed scales. By \eqref{M3},\eqref{M5}, $\|R-\mathbf1\|_2+\|M\|_2+\|\gamma\|_2\le C\mathsf D$. On near rows subtraction gives
\begin{equation*}
|D_i^{\rm par}|^2\le Cr_i[(R_a-1)^2+\gamma_a^2+s_i^2+|M_a|^2].
\end{equation*}

Their sum is at most $C(\mathsf D^2+\sum_a \mathcal A_a)\le C\sqrt k \mathsf D$. Elsewhere the squared length is $r_i/4$ and the remaining mass is bounded by $S-\sum_a R_a\le C\sqrt k \mathsf D$. Thus \eqref{M12} gives $\varsigma\ge c' k^{-1/4}\mathsf D^{3/2}$. For $\mathcal L\le c$ sufficiently small, $S\le2k$, $|\zeta|\le1$ and the comparison $\varsigma\le C(1+\sqrt S)\|\nabla\mathcal L\|$ yields
\begin{equation*}
\|\nabla\mathcal L\|\ge c'' k^{-3/4}\mathcal L^{3/4}.
\end{equation*}

The flow is locally unique. The kernel and spherical gradient are jointly Lipschitz on unit pairs since $\arcsin(u\cdot v)$ equals $\pi/2$ minus spherical distance. The row factors $r_i$ at sources and $\sqrt{r_i}$ at evaluation give local Lipschitz bounds through zero by $|y||\widehat x-\widehat y|\le2|x-y|$. The same argument applies to $J_i$. Zero rows remain zero. Dissipation $\dot{\mathcal L}=-\|\nabla\mathcal L\|^2$ bounds $S$ via the mean and then $b$ via $\zeta$, giving global existence. Within the sublevel the gradient bound forces the limiting loss to be zero. While positive, $-(\mathcal L^{1/4})'\ge(c''/4)k^{-3/4}\|\nabla\mathcal L\|$, giving finite remaining path length. At zero loss the flow is stationary. The limit fits in $L^2$ and hence everywhere by continuity and full Gaussian support.

\end{document}